\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in arbitrary residue classes for forty-nine per cent of the moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\E}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}

\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}

\newcommand{\cS}{\mathcal S}

\newcommand{\cT}{\mathcal T}

\newcommand{\cU}{\mathcal U}

\newcommand{\asw}{\mathrel{\lesssim}}
\newcommand{\gap}{\mathrel{\prec}}
\newcommand{\sm}{\mathbin{\sim}}
\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathbb P}

\newcommand{\ddelta}{\delta_0}
\newcommand{\ve}{\varepsilon_0}
\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Primes in arbitrary residue classes\\[3pt]
for forty-nine per cent of the moduli\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $Y=X^{1/2+10^{-8}}$. We give an explicit family of moduli
in $(Y/\log X,Y]$ occupying more than $49\%$ of every interval
$(cY,Y]$ with $0\le c<1$ fixed, for all sufficiently large $X$.
On this family we prove
\[
 \sum_q\max_{(a,q)=1}\max_{y\le X}
        \left|\pi(y;q,a)-\frac{\pi(y)}{\varphi(q)}\right|
                       \ll_A X(\log X)^{-A}
\]
for every fixed $A>0$. We use different factorizations of a modulus
for different lengths of a convolution. In one range the two smallest
primes in a product of five determine which lengths are needed.
We estimate a matrix of Kloosterman sums by translating its weights
over a kernel and projecting onto the fibres of its rows and columns.
For a second family we shorten two Fourier expansions before taking
a difference. Repeated frequencies reduce the size of the spectrum
by the factor they cost in a fourth moment.
\end{abstract}
\tableofcontents
\section{How far can we choose the class?}\label{sec:question}

For each modulus in an interval above $\sqrt X$, choose the
reduced class in which the error in the prime number theorem
is largest. For how much of the interval can we still prove a
Bombieri--Vinogradov estimate?

Write $\PP$ for the primes and $\Lambda$ for the von Mangoldt function.
For a reduced class $a\bmod q$ put
\[
 \Delta_q(n;a)=\ind_{n\equiv a\bmod q}
                  -\frac{\ind_{(n,q)=1}}{\varphi(q)},\qquad
 E(f;X,q)=\max_{(a,q)=1}\max_{0\le y\le X}
                 \abs{\sum_{n\le y}f(n)\Delta_q(n;a)}.
\]
We take $X$ large. Throughout the application to primes put
\[
          \ddelta=10^{-8},\qquad Y=X^{1/2+\ddelta},\qquad
          \LL=\log X.
\]

\begin{thm}\label{th:main}
There is a family $\cD_X\subset(Y/\LL,Y]$ specified by
the sizes of factors of the modulus such that for each fixed $0\le c<1$
\begin{equation}\label{eq:density}
      \liminf_{X\to\infty}
      \frac{\#(\cD_X\cap(cY,Y])}{(1-c)Y}>0.49 .
\end{equation}
For $f=\Lambda$ and $f=\ind_{\PP}$ and every fixed $A>0$,
\begin{equation}\label{eq:bv}
              \sum_{q\in\cD_X} E(f;X,q)\ll_A X\LL^{-A}.
\end{equation}
\end{thm}

For primes the usual main term $\pi(y)/\varphi(q)$ gives the same
estimate since only primes dividing $q$ have been removed.
For instance in $Y/2<q\le Y$ more than $49\%$ of the moduli
satisfy $E(f;X,q)\le (X/q)\LL^{-A}$ for each fixed $A$ and
all sufficiently large $X$. Indeed apply \eqref{eq:bv} with
$A+1$. The density is a lower bound in each fixed terminal
proportion of the interval. The family contains no prime moduli.

\subsect{Two changes of factorization}
For an integer $n$ we call $\log_X n$ its size in this discussion.
Consider a modulus $utp$ with primes $t,p$ and
\[
       \log_X u\simeq0.078,\qquad \log_X t\simeq0.127,
             \qquad \log_X p\simeq0.295 .
\]
Here and in the next example the last size is prescribed by the
level. Suppose that $u$ has a prime factor of size $0.010$ and
one of size $0.0004$, allowing small perturbations.
For products of two sequences write the length of the shorter
one as $X^{1/2-\beta}$, ignoring logarithmic factors.

The factor $u$ and a divisor for nearly equal lengths give the
range $0\le\beta\le0.0779$. A direct interval argument would
ask for the rest of the range up to $\beta=0.1$. Instead we use a
sieve identity from \cite{Fifth}. It leaves just products of five
primes, each pair of product less than about $X^{0.4221}$.
The two smallest primes have product of size at most $0.4$ and
at least about $0.367$. Thus we can leave a gap and resume at
$\beta=0.1$, but we now have to reach about $0.133$.

Use $t$ as the factor of the modulus that varies in the dispersion
argument. This works from $\beta=0.1$ up to just short of $0.127$.
To go further, adjoin the prime of size $0.010$ to $t$ and
group the first frequencies modulo $t$. The new condition at the
right is $\beta<0.137$ with a small margin. The grouping only
works once $\beta$ exceeds the size of $t$. The prime of size
$0.0004$ takes us across the join. Section~\ref{sec:size}
gives the margins with the excess in the level included.

For a different example, take two primes of sizes $0.057$ and
$0.082$, a factor of size $0.009$ and a remaining prime. We can
use the prime of size $0.082$ together with the factor of size
$0.009$ for lengths close to each other. When $\beta$ is near
$0.1$ we vary the product of the two indicated primes and group
modulo the larger one. After the grouping, two of four Fourier
expansions are much shorter than the others. We will use the
difference between these lengths.

\subsect{Scope and earlier work}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK} treats the
full maximum up to $X^{1/2}\LL^{-B(A)}$. Elliott and Halberstam
\cite{EH} conjectured the estimate for all moduli up to $X^\theta$
for each fixed $\theta<1$. The choice of classes is important.
For a fixed nonzero class see Bombieri, Friedlander and Iwaniec
\cite{BFI,BFIerr}, Maynard \cite{MayI} and the recent
preprints \cite{Column,LiFixed,Zhou,Cubic}. For a related restricted choice
modulo a large factor see \cite{Choices}.

Our starting point for the maximum is Maynard's work
\cite{May} on uniform residue classes. In particular we use
his estimate for three smooth factors and the two successive
applications of Cauchy--Schwarz to nonzero frequencies in his
dispersion method. See also Myung \cite[Theorems 1.4, 1.6 and 1.7]{Myung}
for smooth moduli and families with prescribed prime factors
at larger levels. For higher levels with two or three prescribed
divisors see also \cite{Trees,Dil}. For example
\cite[Theorem 1.2]{Dil} gives more than $10.24\%$ at
$X^{0.50125}$. The estimate for the maximum in
\cite[Theorem 1.1]{Div} gives more than $43\%$ at $X^{0.50001}$.
Theorem~\ref{th:main} increases the proved lower bound on the
proportion at a smaller excess in the exponent. The result on
minorants and majorants in \cite{Fifth} permits larger families
when a fixed relative error is allowed. Here the error has
arbitrary logarithmic savings for the prime count itself.

\subsect{Structure of the proof}
Sections~\ref{sec:forms}--\ref{sec:crossed} treat a linear form in
four Kloosterman weights. A large number of equal values allows
us to average the weights over translations. The fourth moment
of a matrix alone still charges us for repeated rows and columns.
Projecting the weights first removes this cost. For a product of two
primes the repeated rows can come from one prime and the repeated
columns from the other. We translate in the two directions separately.

Sections~\ref{sec:poles} and \ref{sec:spectra} give the two
ingredients of the short Fourier expansion argument.
Sections~\ref{sec:reduce}--\ref{sec:join} apply both methods to
convolutions. Readers interested in the proportion can start at
Section~\ref{sec:family}, which specifies $\cD_X$. The count ends
with rational bounds on integrals of at most three variables.

\subsect{Notation}
Write $e(z)=\exp(2\pi i z)$, $e_q(z)=e(z/q)$, using modular inverses
in the arguments of $e_q$. A star restricts a sum to units and
$\E$ denotes an average with the indicated normalization.
Write $n\sm N$ for $N<n\le2N$. A dyadic size may have fixed
constant factors at either end after subdivision.
All parameters in the analytic estimates are at most polynomial
in the large variable $x$. We write $A\gap B$ for $A\ll Bx^{-\eta}$
with some fixed $\eta>0$. The notation $A\asw B$ allows
$O_\eps(x^\eps)$ as a factor for each fixed $\eps>0$.
When the inputs have power margins we may absorb truncations
at $x^\xi$ with $\xi>0$ chosen sufficiently small.
In the prime application $x=X^{1+o(1)}$.

\section{A linear form in four indices}\label{sec:forms}

For a prime $p$ use the real normalized sum
\[
          L_p(z)=p^{-1/2}\st_{a\bmod p}e_p(a+z/a).
\]
Thus $L_p(0)=-p^{-1/2}$ and $|L_p|\le2$ by Weil \cite[Ch.~11]{IK}.
Let $P$ denote either a prime or a product of two distinct primes.
Set
\[
       L(J)=\prod_{p\mid P} L_p(c_pJ),\qquad (c_p,p)=1 .
\]
This notation allows the units introduced by the Chinese
remainder theorem. For $r_i\asymp R$ prime and $(z_i,r_i)=1$ put
\[
 W_i(l)=\psi_i(l)e(\theta_i l)L_{r_i}(z_i l),\qquad
 J(\mathbf l)=\sum_{i=1}^4 b_i l_i .
\]
The $\psi_i$ are bounded, supported on $[-U,U]$ with bounded
total variation, and $\theta_i$ are arbitrary real numbers.
Assume
\[
  1\le d\le U,\qquad (d,P)=(b_i,dP)=1,\qquad
             20U<\min\big(\min_i r_i,\min_{p\mid P}p\big).
\]
Primes among the $r_i$ may repeat. Write
\[
     A=U^2/d,\qquad V=U^4/d,\qquad
     T=\frac1V\sum_{\mathbf l:\,d\mid J(\mathbf l)}
                       L(J(\mathbf l))\prod_{i=1}^4 W_i(l_i).
\]
At fixed three coordinates the fourth runs through one residue
class modulo $d$, so $T\ll1$.

\begin{thm}\label{th:forms}
Let $E\ge1$ and assume
\begin{equation}\label{eq:fbase}
       E\sqrt R\gap U,\qquad
       \frac{E^4}{A}\min(1,P/V)\gap1,\qquad
       E^4\sqrt P\gap V .
\end{equation}
If $P$ is prime then $E|T|\gap1$.
If $P=p_1p_2$ put $p_+=\max(p_1,p_2)$ and assume also
\begin{equation}\label{eq:fpair}
 R^3\ll U^4,\qquad \sqrt{p_+}\le A,\qquad
 E^2\sqrt P\gap A^2,\qquad E^6\sqrt{Pp_+}\gap AV .
\end{equation}
Then again $E|T|\gap1$.
\end{thm}

Our use of matrix norms, Fej\'er kernels and translations
builds on \cite[\S\S5, 10]{Choices}. We shall group the indices
in pairs and project onto their fibres before estimating
the trace norm. For some of our moduli the volume $V$ exceeds $P$ by a power.
The factor $P/V$ will come from the number of translations of
the weights that preserve the linear form. When two different
pairs of coordinates are responsible for many of these
translations, we must also control the trace norm of the
averaged weight.

\subsect{Complete sums used below}
For a list of translates of $L_p(cy)$, $p\nmid c$, the normalized
Fourier coefficients of their product are $O(p^{-1/2})$ if some
translate occurs an odd number of times, for any fixed number
of translates. This follows from \cite[Corollary 3.3]{FKM}.
The same statement holds for linear maps of nonzero slope
in place of translates, with the same odd multiplicity condition. Values at zero cost $O(1/p)$.
For the square, subtract $1$ to get the same bound at every
frequency. Indeed the mean square is $1-1/p$ by orthogonality,
and the result at nonzero frequencies is also in \cite{FKM}.
In particular the four shifts
\begin{equation}\label{eq:rectangle}
                       0,\ a,\ b,\ a+b
\end{equation}
give this saving if $ab\not\equiv0\bmod p$, even for
$a=\pm b$. See also \cite[Lemma 4.7]{Irving}.
Consequently for a nonzero shift $|h|\le 4U$,
\begin{equation}\label{eq:correlations}
     \sup_{\xi\in\R}
       \abs{\sum_l W_i(l)\ov{W_i(l+h)}e(\xi l)}
                                      \asw\sqrt R .
\end{equation}
To complete the sum use the Fourier expansion of the periodic
product, then the geometric sum estimate and partial summation.
The sum over the frequencies of the geometric bounds is
$O(r_i\log(2r_i))$, uniformly in the real shift. The initial
modulation contributes a constant of modulus one.

\begin{lem}\label{lem:fourth}
For the weights above,
\begin{equation}\label{eq:intfour}
       \int_0^1\abs{\sum_l W_i(l)e(l\theta)}^4\dd\theta
                            \asw U^2+R^{3/2}.
\end{equation}
\end{lem}
\begin{proof}
Drop the initial modulation by translating $\theta$. Write
$r=r_i,z=z_i,\psi=\psi_i$.
Take $\theta=(j+\tau)/r$ and average over $j\bmod r$, then
over $0\le\tau\le1$. The Fourier transform
$r^{-1/2}\sum_{l\bmod r} L_r(zl)e_r(hl)$ is
$D(h)=e_r(-z/h)$ for $h\ne0$, zero otherwise. The polynomial
at this point is
\[
    r^{-1/2}\sum_{a\bmod r} B(a)D(j+a),\qquad
              B(a)=\sum_l\psi(l)e((\tau-a)l/r).
\]
We have $\sum|B|\ll r\log(2r)$ as above and
$\sum|B|^2\ll rU$ by orthogonality. Open the fourth moment.
If the two positive shifts are a permutation of the two negative
ones, use the trivial bound for the average over $j$.
Their contribution is $O(r^{-2}(\sum|B|^2)^2)$.
Otherwise the phase has a simple pole, after combining equal
shifts, so Weil gives $O(r^{-1/2})$ for the average. This costs
$O(r^{-5/2}(\sum|B|)^4)$, proving the lemma.
\end{proof}

\subsect{Counting points of a kernel}
For a pair $D$ of positions write $J_D$ for the corresponding
partial sum. For $a$ dividing $dP$ put
\begin{align*}
  N_a(D)&=\#\{v\in\Z^2:|v|_\infty\le U,\ a\mid J_D(v)\},\\
  \cB&=\{s\in\Z^4:|s|_\infty\le U,\ dP\mid J(s)\},\qquad M=\#\cB .
\end{align*}
Increasing the radii by a fixed factor costs a constant, by covering
with boxes of side at most $U$ and subtracting one point in each.
If $D,F$ partition the positions into two pairs, then
\begin{equation}\label{eq:M}
 N_{dP}(D)N_{dP}(F)\le M,\qquad M\gg\max(1,V/P).
\end{equation}
For the second assertion take a largest fibre of $J\bmod dP$ in
$[0,U]^4$ and subtract one of its points.

We use the following elementary completion rule. For either
two or four indices $i$ and intervals $I_i$ of length $O(U)$,
\begin{equation}\label{eq:fejer}
 \sum_{\nu\bmod a}
     \prod_i\abs{\sum_{l\in I_i} e_a(\nu b_i l)}
   \asw a\,\#\{\mathbf l:|l_i|\le U,\ a\mid\textstyle\sum_i b_i l_i\}.
\end{equation}
Indeed, up to a constant the modulus of each geometric sum
is bounded by the sum of the Fej\'er kernels
$H^{-1}|\sum_{j=1}^H e(j\theta)|^2$ for dyadic $1\le H\ll U$,
where $\theta=\nu b_i/a$. Choose one $H$ comparable to
$\min(U,\|\theta\|_{\R/\Z}^{-1})$ with
$H\|\theta\|_{\R/\Z}\le1/2$, using $H=1$ for bounded minima.
The coefficients of each kernel are nonnegative, bounded by one,
and vanish outside $[-H,H]$. Orthogonality and the enlargement
observation give \eqref{eq:fejer}.

\section{Projecting repeated rows and columns}\label{sec:projection}

Fix the partition $D=\{1,2\}$, $F=\{3,4\}$ and write
$\mathbf l=(v,w)$, $W_D(v)=W_1(v_1)W_2(v_2)$, with the analogous
notation for $F$. Put $M_D=N_{dP}(D)$ and $M_F=N_{dP}(F)$.
For $a\bmod d$ use as rows $v\in[-3U,3U]^2$ with
$J_D(v)\equiv a\bmod d$, and as columns $w$ in the same box
with $J_F(w)\equiv-a\bmod d$. Each set has $O(A)$ points. Define
\[
 K_a(v,w)=A^{-1}L(J(v,w)),\qquad
 B_a(v,w)=A^{-1}\E_{s\in\cB} W_D(v+s_D)W_F(w+s_F).
\]
Since each translation preserves $J\bmod dP$ and all the translated
weights fit in the boxes, we have
\[
                 T=\E_{a\bmod d}\sum_{v,w} K_a(v,w)B_a(v,w).
\]
Here $dA^2=V$. Let $\Pi_D,\Pi_F$ be the orthogonal projections
averaging on fibres of $J_D\bmod dP,J_F\bmod dP$ within the
respective indexing sets. As $K_a=\Pi_D K_a\Pi_F$ we may replace
$B_a$ by $B'_a=\Pi_D B_a\Pi_F$. We take Schatten norms $\|\cdot\|_j$,
the $\ell^j$ norms of the singular values. By trace duality,
interpolation and H\"older in $a$,
\begin{equation}\label{eq:trace}
 |T|^4\le
 \E_a\|K_a\|_4^4\ \E_a\|B'_a\|_2^2\
                        \big(\E_a\|B'_a\|_1\big)^2 .
\end{equation}
In detail $\|B'_a\|_{4/3}\le\|B'_a\|_2^{1/2}\|B'_a\|_1^{1/2}$,
and the three exponents for the outer average are $4,4,2$.

\begin{lem}\label{lem:weights}
For $\xi=R/U^2$ we have
\[
 \E_a\|B'_a\|_2^2\le\E_a\|B_a\|_2^2\asw M^{-1}+\xi,\qquad
 (\E_a\|B'_a\|_1)^2\asw(M_D^{-1}+\xi)(M_F^{-1}+\xi).
\]
\end{lem}
\begin{proof}
Expand the unprojected square and change variables by one
translation. Each difference $h$ has multiplicity at most $M$
and there are $O(M)$ differences. The zero difference costs
$O(1/M)$ after averaging. For any other difference the resulting
normalized correlation, before the multiplicity factor, is
\[
 \frac d{U^4}\sum_{d\mid J(\mathbf l)}
           \prod_i W_i(l_i)\ov{W_i(l_i+h_i)}
   =\sum_{\nu\bmod d}\prod_i
       \left(\frac1U\sum_l W_i(l)\ov{W_i(l+h_i)}e_d(\nu b_i l)\right).
\]
The support of the weights allows summation on all integers.
At least two $h_i$ are nonzero since the coefficients are units
and $dP>20U$. The corresponding two factors are
$O(x^{o(1)}\sqrt R/U)$ by \eqref{eq:correlations}. For each of
the other two the sum of squares in $\nu$ is $O(1)$, by counting
pairs of positions congruent modulo $d\le U$. Cauchy gives
the stated bound. Orthogonal projection is contractive in the
Hilbert--Schmidt norm.

For the trace norm, first fix a translation $s$. Every row fibre
meeting the support contains at least $M_D$ points, by translating
a point of the support by the short row kernel. Squaring the
projected vector gives the sum of squared fibre sums divided
by their respective cardinalities. Replace each denominator
on the support by $M_D$ for an upper bound before opening
the squares. Thus
\begin{align*}
 \frac1A\E_a\|\Pi_D W_D(\cdot+s_D)\|_{\ell^2}^2
 &\le \frac1{U^2 M_D}
 \sum_{\substack{|h|_\infty\le 2U\\dP\mid J_D(h)}}
           \sum_v W_D(v)\ov{W_D(v+h)}\\
 &\asw M_D^{-1}+\xi .
\end{align*}
The average over $a$ has removed the congruence on $v$. Both
components of every nonzero $h$ are nonzero, so we apply
\eqref{eq:correlations} twice. The column bound follows in the
same way. Each translated matrix after both projections has
rank at most one. Its trace norm is the product of the two vector
norms divided by $A$. Cauchy in $a$ and convexity under the
average over $s$ finish the proof.
\end{proof}

\subsect{The fourth power of the matrix norm}
Expanding $\tr((K_a K_a^*)^2)$ gives a rectangle. Write $h,k$
for the two row and column differences, respectively, and put
$H=J_D(h), B=J_F(k)$. We must have $d\mid H,B$ and there
are $O(A)$ choices of each vector. After averaging over $a$
we have a factor $1/A^2$ before the sum over differences.
For each we have the inner sum
\begin{equation}\label{eq:inner}
 \frac1V\sum_{\substack{v,w\\ d\mid J(v,w)}}
        L(J)L(J+H)L(J+B)L(J+H+B),
\end{equation}
where $J=J(v,w)$ and each position runs in an interval
of length $O(U)$ from intersecting the two boxes.
The $O(A(M_D+M_F))$ differences with $P\mid H$ or $P\mid B$
give a total $O((M_D+M_F)/A)$ by the trivial estimate.

For the others put $P_0=(P,HB)$. By \eqref{eq:rectangle} and
the trivial bound at primes dividing $P_0$, every normalized
Fourier coefficient of the product as a function of $J\bmod P$
is $O(\sqrt{P_0/P})$. Insert the Fourier expansion and impose
$d\mid J$ by orthogonality. The two frequencies together
run once through the grid modulo $dP$. By \eqref{eq:fejer},
the sum in \eqref{eq:inner} is
\begin{equation}\label{eq:complete}
           \asw \sqrt{P_0/P}\,\frac{dP M}{dV}
                 =\frac{\sqrt{P_0 P}\,M}{V}.
\end{equation}

\subsect{The prime case}
Suppose $P$ is prime. The remaining differences all have $P_0=1$.
Thus
\[
        \E_a\|K_a\|_4^4\asw
                (M_D+M_F)/A+\sqrt P\,M/V.
\]
If $M\ge1/\xi$, apply Cauchy with the two Hilbert--Schmidt
norms and $\|K_a\|_2\ll1$ to get $|T|\asw\sqrt{\xi}$.
Otherwise $M_D,M_F\le M<1/\xi$, so Lemma~\ref{lem:weights}
and \eqref{eq:trace} give
\begin{equation}\label{eq:gain}
 |T|^4\asw
   \frac{M_D+M_F}{A M M_D M_F}+
                 \frac{\sqrt P}{V M_D M_F}
       \ll \frac1{AM}+\frac{\sqrt P}{V}.
\end{equation}
This proves the prime case of Theorem~\ref{th:forms}
by \eqref{eq:M}. A bound by a constant for the trace norm
of the weights would have left $M_D+M_F$ in the numerator of
the first term.

\section{Rows repeated at one prime and columns at another}\label{sec:crossed}

Let $P=p_1p_2$. An entire row difference can vanish at $p_1$
and a column difference at $p_2$, so that neither prime supplies
cancellation in \eqref{eq:inner}. The two sets of repetitions
themselves provide translations. We use them before taking the
fourth power.

Write
\[
  n=N_{dp_1}(D),\quad m=N_{dp_2}(F),\qquad
                   \alpha=\sqrt{p_1}/A,\quad \gamma=\sqrt{p_2}/A .
\]
Under $R^3\ll U^4$, Lemma~\ref{lem:fourth} gives
$\int_0^1|\sum_l W_i(l)e(l\theta)|^4\dd\theta\asw U^2$.

\begin{lem}\label{lem:two}
With this fourth moment bound and $|W_i|\ll1$,
\begin{equation}\label{eq:two}
 |T|^2\asw\min\left(\frac{1+\gamma m}{n},
       \frac{1+\alpha n}{m},\
                (1/n+\alpha)(1/m+\gamma)\right).
\end{equation}
\end{lem}

\begin{proof}
Use independent uniform $s,t$ in the two sets counted by $n,m$.
The sum for $T$ is unchanged if we average the translate by
$(s,t)$ over these choices, summing over $|v|_\infty,|w|_\infty\le2U$.
The weight after translation is the product
\begin{align*}
 X(v,w)&=\E_s W_D(v+s)L_{p_2}\big(c_{p_2}(J+J_D(s))\big),\\
 Y(v,w)&=\E_t W_F(w+t)L_{p_1}\big(c_{p_1}(J+J_F(t))\big).
\end{align*}
In fact the first shift does not change the argument at $p_1$
and the second does not change it at $p_2$. Use mass $1/V$ at
points of the enlarged box with $d\mid J$. We claim
\begin{equation}\label{eq:X}
            \|X\|_2^2\asw (1+\gamma m)/n .
\end{equation}
The corresponding result for $Y$, Cauchy and the uniform bounds
on both factors then prove \eqref{eq:two}.

Expand the square and replace $v+s$ by $v$. Because of $W_D$
the new $v$ can run over all integers. The difference $h=s'-s$
has normalized multiplicity at most $1/n$ and satisfies
$dp_1\mid J_D(h)$, $|h|_\infty\le2U$. Either coordinate determines
the other here, since $p_1>20U$. Put
\[
   D_{i,h_i}(\theta)=U^{-1}
      \sum_l W_i(l)\ov{W_i(l+h_i)}e(\theta l).
\]
For each fixed $\theta$, Parseval for correlations gives
$\sum_j|D_{i,j}(\theta)|^2\asw1$. Indeed the sum is $U^{-2}$
times the integral of a product of two squared moduli of the
Fourier polynomial of $W_i$, one translated by $\theta$.
Use Cauchy and the fourth moment. By injectivity in each coordinate,
\begin{equation}\label{eq:h}
   \sum_{\substack{|h|_\infty\le2U\\ dp_1\mid J_D(h)}}
         |D_{1,h_1}(b_1\theta)D_{2,h_2}(b_2\theta)|\asw1 .
\end{equation}

The product remaining at $p_2$ is
$L_{p_2}(c_{p_2}J)L_{p_2}(c_{p_2}(J+J_D(h)))$.
Subtract $\ind_{p_2\mid J_D(h)}$ to get normalized Fourier
coefficients of size $O(p_2^{-1/2})$. The constant part,
after inserting the congruence modulo $d$, uses the frequencies
$\theta=\nu/d$. For each of these use \eqref{eq:h}. The two
$w$ sums divided by $U$ apiece cost in total over $\nu$
\[
            \asw d N_d(F)/U^2\ll1
\]
by \eqref{eq:fejer}. This accounts for all the scale factors since
$1/(dV)=1/U^4$. For the centered part use the grid
$\theta=\nu/(dp_2)$. Take absolute values of its Fourier
coefficients before \eqref{eq:h}, which is uniform in $\theta$.
The $w$ sums now cost $\asw dp_2m/U^2$. Including the factor
$1/n$, the two bounds give
\[
         \|X\|_2^2\asw \frac1n+
                 \frac1{n\sqrt{p_2}}\frac{dp_2m}{U^2}.
\]
This is \eqref{eq:X}.
\end{proof}

\subsect{Proof of Theorem~\ref{th:forms} for two primes}
Increase $E$ by a factor $x^\eps$ with $\eps>0$ small enough to
keep all the strict power margins. We show that $|T|\ge1/E$ is
impossible for this increased value. As $\alpha,\gamma\le1$ and
$E^2\alpha\gamma\gap1$, \eqref{eq:two} implies
\begin{equation}\label{eq:nm}
         n,m\asw E^2,\qquad
         nm\asw E^2(1+E^2\sqrt{p_+}/A).
\end{equation}
For $n$, if $\gamma m\le1$ use the first term.
Otherwise $1\asw E^2\gamma(1/n+\alpha)$, so the last summand
can be absorbed. Apply the same proof to $m$. Multiplying the
last bound of \eqref{eq:two} by $nm$ and absorbing the term
in $nm\alpha\gamma$ gives the product bound.
The proof also applies with the primes interchanged.

Again $M\ge1/\xi$ is impossible. In the other case the row
and column projections still give the first term of
\eqref{eq:gain} when the difference vanishes modulo $P$.
In the remaining rectangles we may bound the trace norm
of the weights by a constant and the mean squared
Hilbert--Schmidt norm by $O(x^{o(1)}/M)$.

If just one prime divides $HB$, its extra cost in
\eqref{eq:complete} is at most $\sqrt{p_+}$.
The proportion of such differences, with normalization $A^2$,
is $\asw E^2/A$ by \eqref{eq:nm}, allowing both assignments of
the primes. If $P\mid HB$ then the two primes must occur in
different differences. There are $\asw E^2(1+E^2\sqrt{p_+}/A)$
such pairs by the product bound. Use the trivial bound for
\eqref{eq:inner} on these. By \eqref{eq:trace} we obtain
\[
 |T|^4\asw
    \frac1{AM}+
     \left(\frac{\sqrt P}{V}+\frac{E^2}{M A^2}\right)
              \left(1+E^2\frac{\sqrt{p_+}}A\right).
\]
Since $M\gg V/P$, the ratio of the second summand inside the
first parentheses to the first is $O(E^2\sqrt P/A^2)$.
Now \eqref{eq:fbase}, \eqref{eq:fpair} and \eqref{eq:M}
give $E^4|T|^4\gap1$, a contradiction. This proves the theorem.

\section{A fourth moment with a difference of two inverses}\label{sec:poles}

We now turn to the second example of Section~\ref{sec:question}.
A grouping of frequencies will leave us two variables of length
$A$ in a phase of modulus about $AB$, where $A\le B$.
Their product of lengths can be considerably smaller than the
modulus. We need a bound for a fourth moment sampled at
differences of their inverses.

\begin{lem}\label{lem:poles}
Let $u=p_1p_2$ with distinct primes, let $I$ be an interval of
$K$ integers, $10K<\min(p_1,p_2)$, and let $|g_j|\le1$. Define
\[
  M_u(z)=\frac1u\sum_{y\bmod u}
    \abs{\sum_{\substack{j\in I\\(y+j,u)=1}}
                           g_j e_u(z/(y+j))}^4 .
\]
On units modulo $u$ there is a function $D_u$ such that
\begin{equation}\label{eq:poles}
 M_u(z)\ll K^2+|D_u(z)|,\qquad
 \frac1{\varphi(u)}\st_{z\bmod u}|D_u(z)|^2
               \ll \frac{K^8}{u^{3/2}}+\frac{K^5}u .
\end{equation}
\end{lem}

\begin{proof}
Expand the fourth power. For $\sigma=(1,1,-1,-1)$ write
\[
                   f_{\mathbf j}(y)=\sum_{i=1}^4
                            \frac{\sigma_i}{y+j_i} .
\]
There are $O(K^2)$ lists for which the two multisets of
indices with opposite signs agree. Every other list gives
a rational function with a simple pole in both characteristics.
The normalized sum over $y$ for a unit $z$ is $O(1/\sqrt u)$
by Weil and the Chinese remainder theorem. Among these lists
discard those with repeated positions or a partition into
two pairs of equal sum. They cost $O(K^3/\sqrt u)\ll K^2$.
All the equalities being tested are equivalent on the integers
and in either characteristic by the length assumption.
Let $D_u$ be the contribution of the remaining lists, with
their original coefficients.

\subsect{Comparing the maps}
Over an algebraic closure of $\mathbb F_p$, $p\mid u$, each
remaining function has degree four and is separable. Suppose
$f_{\mathbf j}=f_{\mathbf k}\circ\phi$ with $\phi$ a linear
fractional transformation. At the four poles $x$ of the first map
comparison of residues gives $\phi'(x)\in\{1,-1\}$.
If $\phi$ is non-affine then $\phi'(x)=c/(x-d)^2$.
The four points would form two pairs each with sum $2d$.
Thus $\phi(x)=\pm x+b$.

A nonidentity translation cannot preserve four points since $p>4$.
An automorphism with derivative $-1$ could fix no pole,
by comparison of residues, and would again give two pairs
of equal sum. Thus the group of automorphisms of each source
over its target is trivial. The geometric monodromy group on
the four sheets is primitive. Otherwise a system of two blocks
of size two would give an intermediate field over which the
function field of the source has degree two. Its nonidentity
involution would be a linear fractional automorphism over
the target. A primitive transitive group on four letters acts
transitively on the three partitions into two pairs, since a
nontransitive action on three objects would fix one of them.
Its order is divisible by both four and three, so the group
is $A_4$ or $S_4$.

We claim that the curve
\begin{equation}\label{eq:curve}
                   f_{\mathbf j}(x)=f_{\mathbf k}(y)
\end{equation}
on the open set excluding poles is geometrically irreducible
unless the two maps are equivalent as above. Indeed extend the
base from the target function field to the field of the second
source. The group on the first four sheets becomes a subgroup of
index at most four, since the base extension has degree four.
If intransitive it must have a fixed point. Otherwise it preserves
a two-element subset, whose stabilizer has index six in either group.
A fixed point gives a root $x$ rational in $y$ in \eqref{eq:curve}.
This rational function has degree one by multiplicativity of
degrees. This proves the claim by transitivity on the generic
fibre, since there is no vertical component on the open set.

At each prime there are $O(K^5)$ equivalent pairs of lists.
After fixing the first list and one pole of the second, there
are only boundedly many choices for the slope, translation and
permutation. Each other pole lifts at most once to the interval.

\subsect{Counting the points}
Let $N_p$ count the affine points of \eqref{eq:curve} over
$\mathbb F_p$ away from the poles. For inequivalent maps,
$N_p=p+O(\sqrt p)$ by the Hasse--Weil bound \cite{Sti} applied to the
smooth model. The degree is bounded, so the genus is bounded
and the excluded or singular points change the count by $O(1)$.
For all maps $N_p\le4p$. By orthogonality the correlation of
the two normalized sums, averaged over the nonzero multiplier
modulo $p$, is
\[
                        \frac{pN_p-(p-4)^2}{p^2(p-1)} .
\]
The subtraction of $(p-4)^2$ is the reason to use the units.
This gives $O(p^{-3/2})$ for inequivalent maps and $O(1/p)$
in general. The local correlations multiply. Charge the weaker
bound at both primes to the $O(K^5)$ pairs equivalent at either
prime and the stronger one to the others. This proves
\eqref{eq:poles}.
\end{proof}

\begin{prop}\label{prop:transfer}
Let $R=AB$, $1\le A\le B$, and let $\cU$ be any set of
$u\asymp R$ as in Lemma~\ref{lem:poles}. For each $u$ take
units $c_u,d_u\bmod u$ and allow the interval and the weights
in that lemma to depend on $u$. Put $z=c_u/a-d_u/a'\bmod u$.
Then
\begin{equation}\label{eq:transfer}
 \frac1{RA^2}\sum_{u\in\cU}
    \sum_{\substack{a,a'\sm A\\(aa',u)=(z,u)=1}} M_u(z)
       \asw K^2+\frac{K^4}{A R^{1/4}}+\frac{K^{5/2}}A .
\end{equation}
In particular we get $\asw K^2$ if $K\ll A$ and $K^2\ll A R^{1/4}$.
\end{prop}

\begin{proof}
Let $E_u$ count equalities between two sums of two inverses
of units from $(A,2A]$, taken modulo $u$. By Cauchy applied
to the counts of differences of two inverses, the number of
coincidences of the $z$ above is at most $E_u$. Moreover
\[
                      \sum_{u\in\cU} E_u\asw RA^2+A^4 .
\]
Indeed for a rational equality, write the sum in lowest terms
as $c/d$. The equation $1/a+1/b=c/d$ implies
$(ca-d)(cb-d)=d^2$, which has $O(x^{o(1)})$ possibilities.
In the remaining cases $u$ divides a nonzero integer of polynomial
size after clearing denominators. Apply Cauchy over $u,z$ to the
$D_u$ term of \eqref{eq:poles}. Before division by $RA^2$ its
cost is
\[
          \asw (RA^2+A^4)^{1/2}
                     (RK^8/R^{1/2}+RK^5)^{1/2}.
\]
This gives \eqref{eq:transfer} since $A^2\le R$.
\end{proof}

\section{A difference with two short Fourier expansions}\label{sec:spectra}

We give the analytic estimate for the second family of moduli.
The Fourier variable throughout this section is dual to the
starting residue of a progression. Means and norms on
$\Z/q\Z$ use probability measure. Take $q\asymp Q$ with
powerful part $\prod_{p^j\parallel q,\,j\ge2}p^j\le x^{o(1)}$.
For $(r_i,q)=(c_i,q)=1$ write
\begin{equation}\label{eq:F}
 F_i(w)=\sum_{\substack{n\equiv c_i w\bmod q\\(n,r_i)=1}}
                      \chi(n/N)e_{r_i}(z_i/n).
\end{equation}
Here $\chi$ is fixed, smooth and compactly supported. The $z_i$
can be arbitrary. Let $K=N/Q\ge1$, and take
$1\le T\le U$ with $U^2\gap Q$,
\[
       r_1,r_2\asymp KT,\qquad r_3,r_4\asymp KU.
\]
Use any integer $C$ and a unit $c\bmod q$, and put
\[
  W(w)=\ind_{(w,q)=1}e_q(cC/w),\qquad
  \cT=\E_w W(w)F_1(w)\ov{F_2(w)}F_3(w)\ov{F_4(w)}
\]
with $W$ zero on nonunits. The notation $\widetilde F_i$ permits
replacing the weight by $\chi_0(n/N)e(\theta_i n/N)$ with
$\chi_0$ fixed, smooth and compactly supported and $\theta_i$ real.

\begin{lem}\label{lem:spectra}
Define
\[
          D(q,U)=\max_{d\mid q}\min(d,U^2/d).
\]
Up to negligible error, $|\cT|$ is bounded by $x^{o(1)}$ times
\begin{equation}\label{eq:spectrum}
 \left(\frac U{\sqrt Q}+
              \frac{\sqrt T+(T D(q,U))^{1/4}}{Q^{1/4}}(C,q)^{1/4}\right)
   \|F_1\|_4\|F_2\|_4
                  \int\|\widetilde F_3\|_4\|\widetilde F_4\|_4\,\dd\mu .
\end{equation}
The measure on the two modulation parameters is fixed, positive
and of bounded mass. Negligible errors here and below can be
made $O(x^{-D})$ for each fixed $D$. In particular $D(q,U)\le U$.
If $q=sp$ and every prime factor of $p$ is at least $P_-$, then
\begin{equation}\label{eq:splitshift}
                       D(q,U)\le\max(s,U^2/P_-) .
\end{equation}
Indeed a divisor either divides $s$ or contains a prime of $p$.
\end{lem}

\begin{proof}
Put $\lambda_i=c_i/r_i\bmod q$. By Poisson summation,
with $\widehat\chi(\xi)=\int\chi(y)e(-y\xi)\dd y$,
\begin{equation}\label{eq:poisson}
 F_i(w)=\frac{N}{q r_i}\sum_{l\in\Z}
   \widehat\chi\left(\frac{lN}{qr_i}\right)
       S(z_i,l/q;r_i)e_q(\lambda_i l w),
\quad S(a,b;r)=\st_{y\bmod r}e_r(a/y+by).
\end{equation}
Throughout the proof we may truncate the first two series at
$|l|\le L=\lceil x^\xi T\rceil$ with arbitrarily small fixed
$\xi>0$. Rapid decay with sufficiently many derivatives gives
the stated error. All other costs are polynomial.

\subsect{Moving two factors}
Let $\cB$ be the set of residues $b\bmod q$ with
$\|\lambda_i b/q\|_{\R/\Z}\le1/(10U)$ for $i=3,4$.
Its size is $\gg q/U^2$, by taking differences in a most
populated box of the subdivision of the two circles into
$\lceil 10U\rceil$ intervals each.
Translate $w$ by $b$ and average over $\cB$. For $i=3,4$,
the integer $D_i=r_i\langle\lambda_i b\rangle_q$, with centered
representative, is $O(N)$ and is congruent to $c_i b\bmod q$.
It is a multiple of $r_i$, so the translation has the sole
effect of changing the weight to $\chi((n+D_i)/N)$.
Insert a fixed smooth cutoff $\chi_0(n/N)$ equal to one on all
these supports. By Fourier inversion the new weight is
\[
       \int_\R \widehat\chi(\theta)e(\theta D_i/N)
                         \chi_0(n/N)e(\theta n/N)\dd\theta .
\]
This gives the measure $\dd\mu=\prod_{i=3,4}|\widehat\chi(\theta_i)|
\dd\theta_i$. For each choice of modulations, apply Cauchy in $w$
with $Y(w)=F_1(w)\ov{F_2(w)}$ and expand the square in the shifts.
The bound, before integrating, is
\begin{equation}\label{eq:shift}
 \|\widetilde F_3\|_4\|\widetilde F_4\|_4
 \left(\E_{b,b'\in\cB}
   \abs{\E_w W(w+h)\ov{W(w)}Y(w+h)\ov{Y(w)}}\right)^{1/2},
       \quad h=b-b'.
\end{equation}

\subsect{How many frequencies to count}
Define
\[
 M_0=\#\{(j,k): |j|,|k|\le 4L,\
                    \lambda_1j+\lambda_2 k=0\bmod q\}.
\]
Opening the Fourier series of $|F_1|^4$ and $|F_2|^4$ gives
\begin{equation}\label{eq:overlap}
                    \|Y\|_4^4\le M_0\|F_1\|_4^4\|F_2\|_4^4
\end{equation}
for the truncated series. Indeed each frequency of either
fourth power comes from a unique index on $[-4L,4L]$ as
$8L<q$, and each coefficient is bounded by the mean of that
nonnegative function.

The spectrum $\cL$ of $Y(w+h)\ov{Y(w)}$ is in the image of
the box of radius $2L$ under the same linear map. For each
distinct frequency divisible by $e\mid q$, take one preimage
and add all $M_0$ short kernel elements. The resulting sets
are disjoint within the box of radius $6L$. There, prescribing
one coordinate gives a single class modulo $e$ for the other.
Consequently
\[
 \#\{l\in\cL:e\mid l\}\ll (L^2/e+L)/M_0,\qquad
 \sum_{l\in\cL}\frac{(l,d)^2}{d}\asw\frac{T^2+Td}{M_0}
                                                   \quad(d\mid q).
\]
For the last assertion sum $e^2/d$ times the first estimate
over $e\mid d$. We have put the arbitrarily small losses in
the truncation into $\asw$.

\subsect{The complete difference}
For $d=(h,q)$ the normalized Fourier coefficients satisfy
\begin{equation}\label{eq:DW}
 \abs{\E_w W(w+h)\ov{W(w)} e_q(lw)}
           \asw Q^{-1/2}(C,q)^{1/2}\frac{(l,d)}{\sqrt d}.
\end{equation}
At primes of multiplicity one outside $Ch$ the phase has
two simple poles and Weil applies. At primes dividing $h$
we get a Ramanujan sum. At the other primes dividing $C$,
and on the powerful part, use the trivial bound.
Apply Cauchy on $\cL$ and Parseval. The $\ell^2$ norm of the
coefficients of the product of the two copies of $Y$ is
at most $\|Y\|_4^2$. Thus $M_0$ cancels by \eqref{eq:overlap},
and the absolute value inside \eqref{eq:shift} is
\begin{equation}\label{eq:V}
         \asw Q^{-1/2}(C,q)^{1/2}
                  (T+\sqrt{Td})\|F_1\|_4^2\|F_2\|_4^2 .
\end{equation}

For each $d_0\mid q$ we have
\[
       \Pr(d_0\mid h)\ll U/d_0+U^2/Q .
\]
At fixed $b'$ the possible $\langle\lambda_3 b\rangle_q$ are in
one class modulo $d_0$ in an interval of length $O(q/U)$.
For $d_0>Q/U$ the probability is $O(U^2/Q)$. Use
$\|Y\|_2^2\le\|F_1\|_4^2\|F_2\|_4^2$ for the inner absolute
value in \eqref{eq:shift} there, including $h=0$.
For $d_0\le Q/U$ the cost of $\sqrt d$ in \eqref{eq:V}
restricted to $d=d_0$ satisfies
\[
    \sqrt{d_0}\Pr(d=d_0)\ll
          \min(\sqrt{d_0},U/\sqrt{d_0})\le\sqrt{D(q,U)} .
\]
Sum over the divisors and take the square root in
\eqref{eq:shift} to get \eqref{eq:spectrum}.
\end{proof}

\section{The four progression sums in dispersion}\label{sec:reduce}

Let $\alpha_n,\beta_m$ be supported on $n\sm N,m\sm M$, with
$NM=x$ and bounded by fixed powers of the divisor function
$\tau$. We impose the following Siegel--Walfisz condition on $\alpha$,
uniformly for integers $b,v\ge1$ and $(a,v)=1$:
\begin{equation}\label{eq:sw}
 \abs{\sum_{(n,b)=1}\alpha_n\Delta_v(n;a)}
          \ll_D N\tau(b)^{C_1}(\log N)^{-D}\qquad(D>0)
\end{equation}
with fixed $C_1$. Constants below may depend on the fixed
powers, the implied constants in \eqref{eq:sw} and the
power margins. With $q\asymp Q,t\asymp R$ use
\begin{equation}\label{eq:size}
 \begin{split}
 &\sqrt x(\log x)^{-C_*}\le QR\le x^{0.51},\qquad
                   Q\ge x^{1/4},\quad R\gap Q,\\
 &K=N/Q,\qquad U=R/K,\qquad Z=\max(1,(QR)^2/x),
                      \qquad Z\gap K,\quad Z^2 K\gap R .
 \end{split}
\end{equation}
Here $C_*$ is fixed. We will give sufficient conditions for
\begin{equation}\label{eq:type}
 \sum_{q,t}\max_{(a,qt)=1}\abs{\sum_{n,m}
               \alpha_n\beta_m\Delta_{qt}(nm;a)}
                          \ll_D x(\log x)^{-D}\qquad(D>0).
\end{equation}
The moduli $q$ have a specified divisor $g\asymp G$ coprime to
$q/g$. Labels $t$ are primes or products of two distinct primes,
coprime to $q$. A specified divisor $b_t$ of $t$ has size
$\asymp B$. We require
\begin{equation}\label{eq:cost}
                  GB Z^2 K\gap R,\qquad G,B\ge1 .
\end{equation}
In our applications at least one of $g,b_t$ is one.
We consider sets of pairs, fixing any one witness of each
factorization for each $q$ and each label, respectively.
In a fixed range we can enlarge the sets of pairs because
the summands in \eqref{eq:type} are nonnegative.

We use the dispersion method of \cite[\S\S11--12]{May}
in the form of \cite[\S\S3--5]{Div}. We specify what survives
from that reduction. In particular we will use no assumption
of the form $Z^4R^2\gap\sqrt{QG}\,B$, which would finish
the estimate by \cite[Proposition 2.1]{Div}.

\subsect{The initial comparison}
Since the convolution is bounded by a fixed power of $\tau$,
the progression bound \cite[Lemma 5.1]{Fifth}, applied up
to a sufficiently large constant times $x$, bounds each
summand in \eqref{eq:type} by $\ll(x/(qt))(\log x)^{O(1)}$.
The reduced-class average satisfies the same bound.
In particular we may remove moduli with powerful part exceeding
$(\log x)^{D_1}$, using any sufficiently large $D_1$.
Indeed powerful integers up to $H$ have count $O(\sqrt H)$
by their representation as $a^2b^3$. Sum over their multiples,
using the divisor moment bounds and Cauchy to allow the
multiplicity of representations. No prime needs to be moved
out of $t$.

Compare two lists of reduced classes, each assigning one class
to every pair $(q,t)$. Averaging the second gives the term
involving $\varphi(qt)$. In each list the class at $(q,t)$
is fixed independently of the second label $u$ that appears
on squaring. This will allow us to vary $u$ while keeping
the coefficients of the phase modulo $t$ fixed.
Cauchy in $q,m$ after inserting phases costs
$O(QM(\log x)^{O(1)})$ in the square. Majorize the $m$ interval
by a smooth nonnegative weight $\psi(m/M)$ and expand.
The two labels in one term, now denoted $t,u$, must give
an expression independent of the lists up to
$O_D(MN^2 Q^{-1}(\log x)^{-D})$ in the sum of squares.

For clarity, we require in each of the applications that
every possible nontrivial common factor of the two labels
have size $R_0$ satisfying $ZK\gap R_0^2$.
The common factor terms are negligible. In a dyadic range for
$(t,u)$ their ratio to $MN^2/Q$ is
\begin{equation}\label{eq:shared}
             \asw ZK/R_0^2+1/R_0+1/K+Z/(R_0 N).
\end{equation}
Here is the count from \cite[\S3]{Div}. Write $q_0=q(t,u)$,
$P_0=QR_0$, $V_0=R/R_0$. The pair of $n$ variables lies in a
lattice of determinant $q_0$. If it contains two independent
admissible vectors the number of such pairs is $O(N^2/P_0)$,
since rounding in their span gives covering radius $O(N)$.
The $m$ variable is in one class modulo $qtu/(t,u)$.
This costs $\asw P_0 V_0^2(N^2/P_0)(1+M/(P_0 V_0^2))$.
Otherwise all admissible pairs are multiples $j$ of a single
primitive direction. The product $jm$ lies in one class modulo
the same modulus, giving cost $\asw NM+P_0V_0^2$ by the divisor
bound. These estimates give \eqref{eq:shared}, including when
$R_0<K$.

For coprime labels apply Poisson summation in $m$ modulo $qtu$.
The frequency zero is independent of the lists to the required
accuracy by the mean term argument of \cite[\S3]{Div}. Its
input, uniformly in the second label $u$, is
\begin{equation}\label{eq:bdh}
   \sum_{q\asymp Q}\st_{a\bmod q}
     \abs{\sum_{(n,u)=1}\alpha_n\Delta_q(n;a)}^2
                         \ll_D N^2(\log N)^{-D} .
\end{equation}
Indeed, by character orthogonality write $q=dv$ with $v>1$
the conductor. Use \eqref{eq:sw} on $(n,du)=1$ for $v$ up to
a sufficiently large logarithmic power, noting $\tau(u)\le4$.
For larger $v\sm V$ the multiplicative large sieve gives
$\ll(\log N)^{O(1)}N(V+N/V)$ before the factor $1/\varphi(d)$.
Sum the latter factor and use $Q\gap N$. To use \eqref{eq:bdh}
fix $t,u$ and apply Cauchy in $q,n_1$ to the error in the
$n_2$ sum. The two factors are
$\ll(QN)^{1/2}(\log x)^{O(1)}$ and
$\ll(N/Q)^{1/2}N(\log x)^{-D/2}$, since the class of $n_2$
fixes that of $n_1$. Multiplying by $O(M/(QR^2))$ and summing
over labels gives the required error. The four list-independent
terms cancel.

\subsect{Two applications of Cauchy}
Put $H=x^\xi ZK$ for a sufficiently small fixed $\xi>0$.
The nonzero frequencies satisfy $0<|h|\le H$ up to negligible
tails since $Q R^2/M\le ZK$. We retain the full denominators
in the phases, even if a frequency and a label share a prime.
At fixed $q$ the resulting sum after extraction of $O(M/(QR^2))$
has the form
\begin{align}
 \cS_3={}&\sum_{t,u,h} d_t d'_u d''_h
      \st_{w\bmod q}e_q(h/(tu w))
   \sum_{\substack{n\equiv c_t w\bmod q\\ (n,t)=1}}
        \alpha'_n e_t(\gamma_t h/(un))
                  \notag\\
 &\hspace{35mm}\times
   \sum_{\substack{n'\equiv c_u w\bmod q\\ (n',u)=1}}
        \beta'_{n'} e_u(\gamma_u h/(tn')).                    \label{eq:s3}
\end{align}
Here the two lists can be different. The $c_i$ are units modulo
$q$ and the $\gamma_i$ units modulo the respective labels, arising
by the Chinese remainder theorem with $m\equiv 1/w\bmod q$.
The two integer coefficients are supported on the $N$ interval.
All coefficients can be bounded by one after $x^{o(1)}$ rescaling.
The separation of weights is by partial summation in $t,u,h$
at fixed $q$. All scaled mixed derivatives of
$\widehat\psi(Mh/(qtu))$ are bounded by rapid decay.
Only $(t,u)=1$ couples the two label ranges.

Let $\E_q$ stand for $Q^{-1}\sum_q$ over the prescribed range.
It suffices to prove $\E_q|\cS_3|\gap Q K^2 R^2$.
At fixed $t,n$ the residue $w$ is fixed. Group by $h/u\bmod b_t$
and apply Cauchy in $t,n$ and this class. The part of the phase
modulo $b_t$ is constant within the group. Drop it on taking
absolute values, then remove $(n,b_t)=1$ by positivity
\emph{before} expanding the square. Keep $(n,t/b_t)=1$ and
majorize the interval by a fixed smooth weight $\chi(n/N)$.
This costs $O(NRB)$ in the square. With $v,j$ denoting a
second copy of $u,h$ put
\[
           \Delta=hv-ju,\qquad
           U_{u,z}(w)=\sum_{\substack{n'\equiv c_u w\bmod q\\(n',u)=1}}
                   \beta'_{n'} e_u(\gamma_u z/n').
\]
The remaining sum $\cS_4$ is over $u,v,t,h,j,w$ with
$b_t\mid\Delta$, $(t,uv)=1$, $(w,q)=1$, of
\begin{equation}\label{eq:s4}
   e_q(\Delta/(tuv w))F_t(w)
                      U_{u,h/t}(w)\ov{U_{v,j/t}(w)}
\end{equation}
times coefficients of modulus at most one independent of $w$.
In \eqref{eq:F} the parameters for $F_t$ are
$r_t=t/b_t$, $z_t=\gamma_t\Delta/(b_t uv)$, dividing $\Delta$
first. Our target is
\[
                      \E_q|\cS_4|\gap QK^3R^3/B .
\]

First suppose that all primes in the labels exceed $2H$.
We may then remove $t\mid\Delta$ as follows. Orthogonality gives
\[
               \sum_{w\bmod q}\sum_{z\bmod u}|U_{u,z}(w)|^2
                           \ll Q K(R+K) .
\]
For $\Delta=0$ we have $h=j,u=v$. At $u,z=h/t\bmod u$ fixed
there are $O(H)$ choices of $h,t$ since $t\asymp u$ and
$z$ is a unit. For $t\mid\Delta\ne0$ there are $O(H^2)$
choices of $h,j,t,v$ at fixed $u,z$, since $h$ fixes $t$
modulo $u$ and then $h,j,t$ fix $v$ modulo $t$.
Use $|F_t|\ll K$ and the mean of the two squared moduli
in place of the product of the $U$ factors. By symmetry the
ratios to the target are respectively $\asw BZ/R$ and
$\asw BZ^2K/R$, admissible by \eqref{eq:cost}.
In Section~\ref{sec:join} the small primes in the labels need
not exceed $2H$. There $B=G=1$ and we retain all terms.

Expand the two $U$ factors in the remaining part of \eqref{eq:s4}.
Group by $\Delta/(tuv)\bmod g$ before applying Cauchy in
$u,v,w$, the two integers in their respective progressions and
this class. This costs $O(GR^2QK^2)$ in the square. Use the same
smooth majorant, keeping the two unit restrictions. Write
\[
  \Delta'=h'v-j'u,\quad P_2=ht'-h't,\quad P_3=jt'-j't,\qquad
                       C=t'\Delta-t\Delta'=vP_2-uP_3.
\]
We have $b_{t'}\mid\Delta'$ and $g\mid C$. The second copy $F_{t'}$
is as above with primes on $t,h,j$. The two new sums have
\[
       r_u=u,\quad r_v=v,\quad z_u=\gamma_u P_2/(tt'),\quad
                                    z_v=\gamma_v P_3/(tt').
\]
For $W(w)=\ind_{(w,q)=1}e_q(C/(tt'uv w))$ set
\begin{equation}\label{eq:four}
       \cT=\E_{w\bmod q} W(w) F_t(w)\ov{F_{t'}(w)}
                                      F_u(w)\ov{F_v(w)} .
\end{equation}
The target for the remaining sum of squares is a power saving
over $QK^4R^4/(GB^2)$ after $\E_q$. This is
$(QK^3R^3/B)^2/(GR^2QK^2)$, from the last Cauchy step. Thus it is sufficient that
\begin{equation}\label{eq:target}
       Z^4\,\frac{GB^2}{QR^4 H^4}
           \sum_{q,t,t',u,v,h,j,h',j'}|\cT|\gap1 .
\end{equation}
Indeed $H/K=x^\xi Z$ and the $w$ sum costs $O(Q)$ times its
average. We always choose $\xi$ after all power margins.
The sum keeps the stated divisibilities, $(tt',uv)=1$,
$(q,tt'uv)=1$, the four nonzero frequency bounds, and the two
non-divisibilities by $t,t'$ when the indicated removal was made.
No restriction is imposed between $t,t'$ or between $u,v$.

\section{One prime in the variable factor}\label{sec:single}

Take $t$ prime, $B=1$, and $q=gps$ with the three factors pairwise
coprime, $p\asymp P$ prime or a product of two distinct primes,
$s\asymp S$, $Q=GPS$. Size equalities here and below allow fixed
factors. In particular $s=S=1$ is allowed. Put
\begin{equation}\label{eq:E}
             E=\max(1,Z^4 R^2/(G\sqrt P)).
\end{equation}

\begin{prop}\label{prop:single}
Assume \eqref{eq:size}, \eqref{eq:cost}, $ZK\gap\sqrt R$,
and that each prime of $p$ is $\gg R$.
Suppose
\begin{equation}\label{eq:oneprime}
    E\sqrt R\gap U,\qquad
    E^4\frac G{U^2}\min(1,GP/U^4)\gap1,\qquad
    E^4G\sqrt P\gap U^4 .
\end{equation}
For $p$ with two prime factors suppose also, writing $P_+$ for
an upper bound for its larger prime, that
\begin{equation}\label{eq:twoprime}
 R^3\ll U^4,\qquad G\sqrt{P_+}\gap U^2,\qquad
 E^2G^2\sqrt P\gap U^4,\qquad E^6G^2\sqrt{P P_+}\gap U^6.
\end{equation}
Then \eqref{eq:type} holds.
\end{prop}

\begin{proof}
Every prime in the labels exceeds $2H$ and a shared label
satisfies \eqref{eq:shared} with saving. Use
\eqref{eq:target} with $t\nmid\Delta,t'\nmid\Delta'$.
Recall two useful bounds for \eqref{eq:F} at a squarefree
$r\asymp R$ coprime to $q$. If $D=(r,z)$, $r_*=r/D$, then
\begin{equation}\label{eq:PD}
 \|\widehat F\|_1\asw \sqrt{r_*}+K/r_*,\qquad
                       \|F\|_2^2\asw K+K^2/r_*^2 .
\end{equation}
The first norm sums the moduli of the Fourier coefficients.
Indeed the zero index in \eqref{eq:poisson} costs $O(K/r_*)$
by the Ramanujan sum. For nonzero $|l|\le x^\xi r/K$,
Weil and the Ramanujan sum bound give
$|S(z,l/q;r)|\asw\sqrt{r_*}(l,D)$. Use
$\sum_{1\le l\le L}(l,D)^j\le L D^{j-1}\tau(D)$ for $j=1,2$.
The indices are distinct modulo $q$ by \eqref{eq:size},
so the second estimate follows by Parseval. The same proof
applies at any smaller $r$ with $K\ll r$.

\subsect{Equality of the rational arguments}
For $C=0$ reduction of $\Delta/t=\Delta'/t'$ gives $t=t'$.
If $u\ne v$ then $h=h',j=j'$ since $2H<\min(u,v)$.
If $u=v$ we have $h-j=h'-j'$. This gives
$O(R^3H^2+R^2H^3)$ choices. The two first factors in
\eqref{eq:four} have product of mean absolute value $\asw K$
by \eqref{eq:PD}, and the last two are each $O(K)$.
The contribution to \eqref{eq:target} is $\asw GZ^2K/R$.

\subsect{The two uses of $g$}
Let $C\ne0$. At fixed labels and frequencies $g\mid C$
gives $O(x^{o(1)})$ choices, paying the factor $G$ in
\eqref{eq:target}. The same divisibility makes the complete
sum at $g$ a Ramanujan sum. Indeed insert the four series
\eqref{eq:poisson}, changing signs of the indices at conjugated
positions or absorbing them in the coefficients. Write
\[
           J(\mathbf l)=\sum_{i=t,t',u,v}\lambda_i l_i\bmod q
\]
with all $\lambda_i$ units. The average over $w$ in each term
factors into
\begin{equation}\label{eq:three}
 \frac{c_g(J)}g,\qquad
 \prod_{\pi\mid p}\frac1\pi
       \st_{w\bmod\pi} e_\pi(\mu_\pi C/w+\nu_\pi J w),\qquad
 \frac1s\st_{w\bmod s} e_s(\mu_s C/w+\nu_s J w)
\end{equation}
for fixed units $\mu,\nu$ and the Ramanujan sum $c_g$.
In the product $\pi$ runs over primes. For $s=1$ the last
factor is one.

Truncate at $U'=\lceil x^\xi U\rceil$. For the inner two
positions $t,t'$ each coefficient is $O(K/\sqrt R)$ by
primitivity. The other two series cost $\asw\sqrt R$ apiece
in absolute sum, even for zero arguments, since $K\ll\sqrt R$.
Use one of $t,t'$ and
\[
    \sum_{|l|\le U'} |c_g(b l+b')|
        \le\sum_{d\mid g}d\#\{|l|\le U':d\mid bl+b'\}\asw U'
                               \quad ((b,g)=1),
\]
since $G\gap U$. This gives, for $D=(C,p)$,
\[
                     |\cT|\asw\frac{R^2}{G}\sqrt{D/P}.
\]
For $D>1$, summing over $p$ at fixed $C$ costs at most
$O(P/D)$ per $D\mid C$. Since $D\gg R$, the contribution
to \eqref{eq:target} is $\asw E/\sqrt R\gap1$ by
\eqref{eq:oneprime} and $U\gap R$. If $D=1$ but
$u\mid P_2$, a nonzero $P_2$ fixes $u$ up to $O(x^{o(1)})$
choices. When $P_2=0$ we have $t=t'$ since both frequencies
are smaller than the primes. Either way a factor $R$ is saved.
The same applies to $v\mid P_3$, so these cases cost $\asw E/R$.

\subsect{The four weights}
In the remaining terms, the product over $\pi$ in
\eqref{eq:three} is $p^{-1/2}L(J)$ with units as in
Section~\ref{sec:forms}. Expand the last factor as a sum
of modulations of the four individual weights with total
absolute coefficient at most one. For each of the four primes
$r_i$ the identity
$S(z_i,l/q;r_i)=\sqrt{r_i}L_{r_i}(z_i l/q)$
now gives precisely such a weight, with a possible sign
in the multiplier. It holds at $l=0$ as well.
After factoring out $O(K/\sqrt R)$ per position the remaining
cutoffs have uniformly bounded variation by rapid decay.
Use
\[
                     c_g(J)=\sum_{d\mid g}\mu(g/d)d\,\ind_{d\mid J}.
\]
For each $d$ apply Theorem~\ref{th:forms} at length $U'$ with
the actual integer $p$ in place of its scale $P$.
Conditions \eqref{eq:oneprime} and \eqref{eq:twoprime}
dominate the hypotheses there, since $d\ll G$ and $U'\ge U$.
Also $20U'<\min_i r_i$ and $20U'<\min_{\pi\mid p}\pi$
for sufficiently small $\xi$. The bound for \eqref{eq:four}
has a power saving over
\[
                  \frac{K^4}{R^2G\sqrt P}\frac{(U')^4}{E}.
\]
The factor $d$ in the expansion has canceled the $1/d$
in the volume. There are $O(x^{o(1)})$ choices of $d$ and,
as already noted, of $g\mid C$ for fixed labels and frequencies.
Thus \eqref{eq:target} follows by \eqref{eq:E} on taking
$\xi$ small enough.
\end{proof}

\section{Two primes in the variable factor}\label{sec:pair}

We keep \eqref{eq:size} and take $G=1$. Suppose
\[
 q=sp,\quad s\asymp S,\quad p\asymp P,\quad p>1,\quad
 t=a_t b_t,\quad a_t\sm A,\ b_t\sm B\text{ distinct primes},
\]
with $A\le B$, $R=AB$, $Q=SP$ and $(q,t)=1$. Suppose every
prime factor of $p$ is at least $P_-$. Set $T=A/K$.
The first two sums will have shorter periods in the integer
variable but the same number of terms in each progression.
The shorter spectral length in Lemma~\ref{lem:spectra} will be
$T$ because of the grouping modulo $b_t$.

\begin{prop}\label{prop:pair}
In addition to \eqref{eq:size} assume
\begin{align}
 & Z^2K\gap A,\quad S\ll T,\quad A^2\ll P_-,\quad
          Z^4R\gap\sqrt Q,\quad K^2\ll A R^{1/4},\label{eq:mix1}\\
 & Z^{16}K^8 T\max(T,U^2/P_-)\gap Q,\qquad Z^8K^4U^2\gap Q .                 \label{eq:mix2}
\end{align}
Then \eqref{eq:type} holds.
\end{prop}

\begin{proof}
Since $BZ^2K\gap R$, \eqref{eq:cost} holds, the primes
in the labels exceed $2H$ and a common factor costs
\eqref{eq:shared} with saving. In \eqref{eq:target} we have
$b_t\mid\Delta$, $b_{t'}\mid\Delta'$,
$t\nmid\Delta$ and $t'\nmid\Delta'$. In particular both
integer differences are nonzero. We use $\E$ for the sum in
\eqref{eq:target} with normalization $B^2/(Q R^4 H^4)$.
It has mass $\asw1$ as an upper bound. In fact, given $u,v$
and the four frequencies, the two $b$ factors are divisors
of the respective differences, leaving $O(A^2)$ choices of
the two $a$ factors.

\subsect{The equation $C=0$}
We include the count since using the short periods here matters.
As the reduced denominators of $\Delta/t,\Delta'/t'$ agree,
we have $a_t=a_{t'}$. Write $u=d u_1,v=d v_1$ with $d=(u,v)$.
There is an integer $l$ with
\begin{equation}\label{eq:eqrat}
        h b_{t'}-h'b_t=u_1 l,\qquad j b_{t'}-j'b_t=v_1 l .
\end{equation}
For $l=0$ the two copies are identical by coprimality.
Given $u,v,h,j$ we have $\asw A$ choices for $t$ since
$b_t\mid\Delta$. As in Section~\ref{sec:single}, use
$\asw K$ for the first two factors in mean and $O(K^2)$
for the last two. The cost in \eqref{eq:target} is $\asw Z^2 K/A$.

For $l\ne0$, in a dyadic range $d\asymp D$ the choices of
$d,u_1,v_1,h,j$ number $O(D(R/D)^2H^2)$.
Now $b_t$ divides $hv_1-ju_1\ne0$ and there are
$O(HBD/R)$ choices of $l$ by \eqref{eq:eqrat}.
The first equation fixes $b_{t'}$ modulo $b_t$,
leaving $O(1)$ choices, and both new frequencies are fixed.
There are $O(A)$ choices for the common prime. This gives
$\asw R^2 H^3$ tuples. At each the trivial bound for the
last two factors and \eqref{eq:PD} for the first two give
$|\cT|\asw K^3$. Hence this case costs $\asw Z^3 K^2/A^2$,
again sufficient. In this application we can take the same
two factors in mean square on both parts of the diagonal.

\subsect{Removing nonunits}
For $C\ne0$, \eqref{eq:PD} gives
\[
                       |\cT|\asw AR (C,q)^{1/2}/\sqrt Q
\]
by applying Weil to the average of $W$ against one character.
At fixed labels and frequencies the normalized sum over
$q$ of $(C,q)^\rho$ is $\asw1$ for $0\le\rho\le1$ by summing
over divisors of $C$. Restricting to $(C,p)>1$ gives
$\asw P_-^{-1/2}$ at $\rho=1/2$ by the same argument over
divisors at least $P_-$. This suffices by \eqref{eq:mix1}.
For $(u,P_2)>1$, fix $u,v$, the frequencies, the two $b$ factors
and $a_t$. Then $a_{t'}$ is in one class modulo a prime of $u$,
since $h b_{t'}$ is a unit there. This leaves $O(1)$ choices
in place of $O(A)$. The same applies to $(v,P_3)>1$.
Counting $q$ last gives a total $\asw Z^4R/\sqrt Q$.
Henceforth $(p,C)=1$ and all four multipliers are units.

\subsect{Fourth moments in the two longer progressions}
We claim
\begin{equation}\label{eq:outer}
                  \E\|\widetilde F_i\|_4^4\asw K^2
                                    \quad(i=u,v)
\end{equation}
with the modifications in Lemma~\ref{lem:spectra}.
For $i=u$, let $n_0\in[0,q)$ represent $c_u w\bmod q$.
Write $n=n_0+jq$, $|j|\le C_2K$. Separate $\chi_0$ by Fourier
inversion and apply H\"older with its absolutely integrable
transform. At fixed frequency the factor of modulus one in $n_0$
can be dropped and the weights on $j$ are bounded, independent
of $w$. Since $n_0$ ranges over a complete residue system
modulo $q\gg R$, the positive average over $w$ is at most
a constant times the complete average in $y=n_0/q\bmod u$.
This yields $M_u(z_u/q)$ as in Lemma~\ref{lem:poles}, with
length $O(K)$, integrated against a fixed measure of bounded mass.

Fix $q,v,h,j,h',j'$, where $j$ now denotes the original frequency
in \eqref{eq:s4}. For each $u$ there are $O(x^{o(1)})$ choices
of $b_t,b_{t'}$, by the two divisibilities. At any one choice
for each $u$, the argument $z_u/q$ is of the form
$c/a_t-d/a_{t'}$ for units modulo $u$ depending only on the
fixed data, $u$ and the two choices. We may sum over all
$a_t,a_{t'}\sm A$ subject to the unit conditions. Apply
Proposition~\ref{prop:transfer} to these three variables.
One can order the available pairs of divisors for each $u$
and apply it at each rank, omitting $u$ where the rank is
absent. The normalization is $RA^2$, precisely what remains
after averaging the fixed data. This proves \eqref{eq:outer}.
The proof for $v$ interchanges $u,v$ and the two frequency pairs.
We also have the pointwise bound
\begin{equation}\label{eq:point}
       \|\widetilde F_i\|_4^4\asw K^2+K^4/\sqrt R
\end{equation}
by the first complete sum estimate in the proof of
Lemma~\ref{lem:poles} applied to all nonidentity terms.

\subsect{Fourth moments at the two shorter periods}
For a prime $\ell\sm A$ consider \eqref{eq:F} with period
$r_i=\ell$, $z_i=z$, and fixed progression coefficient.
The average of $\|F_i\|_4^4$ over $z\ne0\bmod\ell$ is
$\asw K^2$. If $K\le\sqrt\ell$, separate the starting point
as above and extend the average in $z$ to all residues by
positivity. There are $O(K^2)$ identities between the two
pairs of inverse functions of the starting point. For each
other list equality holds at $O(1)$ starting points, giving
$O(K^2+K^4/\ell)$ by orthogonality.

For $K>\sqrt\ell$ use \eqref{eq:poisson}. The zero index
costs $O(K/\ell)$. For the other $|l|\ll x^\xi T$ the
coefficients are bounded weights independent of $z$ times
$(K/\sqrt\ell)L_\ell(zl/q)$. Orthogonality in $w$ gives
one exact additive relation on four indices since
$q\gg R$. Of the $O((x^\xi T)^3)$ lists, $O((x^\xi T)^2)$
have each index occurring with even multiplicity.
On all others \cite[Corollary 3.3]{FKM} saves $\ell^{1/2}$
in the $z$ average since the indices are nonzero and distinct
indices give distinct dilations. Thus the bound is
$\asw K^4\ell^{-2}(T^2+T^3/\sqrt\ell)\ll K^2$ up to the
arbitrarily small truncation losses.

At fixed $q,t,u,h,j$ the label $v$ is in a prescribed class
modulo $b_t$ and $z_t$ fixes its class modulo $a_t$,
since $j$ is a unit. Thus the sum of the fourth moments over
$v$ is $\asw AK^2$. For given $h',j'$ choose $b_{t'}\mid\Delta'$
and then $a_{t'}$ in $O(A)$ ways. This proves
\[
                        \E\|F_i\|_4^4\asw K^2\qquad (i=t,t').
\]
If $H\ge\sqrt S$ we have in addition
\begin{equation}\label{eq:weighted}
                 \E (C,s)^{1/2}\|F_i\|_4^4\asw K^2\qquad (i=t,t').
\end{equation}
Indeed, for $i=t$ keep all variables except $t',h',j'$ fixed.
Write $D=\Delta/b_t,D'=\Delta'/b_{t'}$.
For $d\mid s$ the condition $d\mid C$ is
$a_{t'}D\equiv a_tD'\bmod d$. With $e=(D,d)$ this implies
$e\mid\Delta'$, fixing $j'$ modulo $e$ at fixed $h'$.
After choosing $b_{t'}$ by divisibility, $a_{t'}$ lies
in one class modulo $d/e$, where $d\ll T\ll A$.
The total count with weight $\sqrt d$ is
\[
              \asw H^2 A\frac{e}{\sqrt d}
                           (1/e+1/H)\ll H^2 A .
\]
Sum over $d\mid s$ and use the same sum over $v$ as before.
The roles of the two copies can be exchanged.

\subsect{Conclusion}
Apply Lemma~\ref{lem:spectra} with \eqref{eq:splitshift},
using $s\ll T\gap U$ and $U^2\gap Q$. If $H\ge\sqrt S$, split $(C,q)^{1/4}=(C,s)^{1/4}$
equally between the first two norms. Use H\"older with four
equal exponents, \eqref{eq:weighted} and \eqref{eq:outer}.
Otherwise $K^2\ll S\ll\sqrt R$ so both outer fourth moments
are $\asw K^2$ pointwise by \eqref{eq:point}. Use H\"older
with exponents $4,4,2$ for the first two norms and the gcd,
using $\E(C,q)^{1/2}\asw1$ for $C\ne0$.
In both cases the remaining cost in \eqref{eq:target} is
\[
               \asw Z^4 K^2\left(\frac U{\sqrt Q}+
         \left(\frac{T\max(T,U^2/P_-)}Q\right)^{1/4}\right)\gap1
\]
by \eqref{eq:mix2}.
\end{proof}

\section{Crossing the size of a prime divisor}\label{sec:join}

Suppose the modulus has a prime divisor of size $r$.
When the shorter convolution factor has length $x^{1/2-\beta}$,
using this prime as variable factor in Section~\ref{sec:single}
requires $\beta<r$ with a margin.
Once $\beta>r$ with a margin, we can instead use the prime
to group the first frequencies as in Section~\ref{sec:reduce}.
The following estimate covers the join. It also explains why
an extra prime in a short range is useful.

\begin{prop}\label{prop:join}
Let $\ddelta=10^{-8}$ and take $QR$ as in \eqref{eq:size}.
Let the labels be products of two distinct primes of sizes
$r,w$ in base $x$, with
\[
  1/10\le r\le 2/15,\qquad 7\ddelta\le w\le0.001,\qquad
       \log_x(QR)=1/2+d,\qquad 0\le d\le\ddelta .
\]
Write $N=x^{1/2-\beta}$. Then \eqref{eq:type} holds for
\begin{equation}\label{eq:join}
              r-4\ddelta\le\beta\le r+7\ddelta/2 .
\end{equation}
All size bounds in this display and the preceding one allow
$o(1)$ errors, retaining $QR\ge\sqrt x(\log x)^{-C_*}$.
\end{prop}

\begin{proof}
Take $g=B=1$. The size $k=\log_x K$ is $r+w-\beta-d+o(1)$,
so $w-4.5\ddelta\le k\le w+4\ddelta$ up to $o(1)$.
Thus $Z\gap K$ and $ZK\gap x^{2w}$.
The other conditions of \eqref{eq:size} hold and
\eqref{eq:shared} saves a power. Use the reduction to
\eqref{eq:target} without removing any $\Delta$ after the
first Cauchy. There is no need to make $h$ coprime to a label.

The normalized count of $C=0$ is $O(1/R)$, since $\Delta=0$
fixes $v$ given $h,j,u$ and otherwise $C=0$ fixes $t'$ at
all other data fixed. The four factors cost $O(K^4)$, so this
gives $O(Z^4K^4/R)$. For $C\ne0$, averaging $(C,q)^{1/4}$
over $q$ costs $\asw1$ by summing on divisors. Use
Lemma~\ref{lem:spectra} with $T=U$ and all norms bounded
by $O(K)$. We obtain a total
\[
             \asw Z^4 K^4\big(1/R+U/\sqrt Q+\sqrt U/Q^{1/4}\big)
                   \gap1 .
\]
Indeed $\log_x Q\ge0.365+o(1)$, $\log_x U\le r+4.5\ddelta+o(1)$
and $k\le0.001+4\ddelta+o(1)$.
\end{proof}

\section{The family of moduli}\label{sec:family}

We now specify the family in Theorem~\ref{th:main}.
Every size in this section is a logarithm to base $X$. Write
\[
  \delta=\ddelta=10^{-8},\quad L=7\delta,\quad \eta=0.001,\quad
  D=0.001001,\quad B=0.0395,\quad \ve=100\delta .
\]
We work with $Y/\LL<\ell\le Y$ and impose three preliminary
requirements.
\begin{enumerate}
\item No prime of size at least $L$ divides $\ell$ twice.
\item Some prime divisor $V$ has size in $[102\delta,0.037]$.
\item The first prime divisor of size at least $L$ has size
$w\le\eta$. Denote this prime by $w_*$ and put $e=w+25\delta$.
\end{enumerate}
A prime divisor of size at most $B$ will be called small, one
of size in $(B,0.1]$ intermediate, and one above $0.1$ large.

Take the union of the following three families subject to the
preliminary requirements. The first is a previously available
test. It accounts for most of the density.

\subsect{I. A divisor test}
There are divisors $W,R_*$ of $\ell$, a divisor $G_*$ of
$\ell/R_*$ and a divisor $E_1$ of $R_*$. Write $z,\rho,\gamma,e_1$
for their sizes in that order. Require
\begin{equation}\label{eq:firsttest}
  \begin{split}
      0.1+4\delta&<\rho\le0.14,\qquad
           \gamma+e_1+6\delta<z<0.1-3\delta,\\
      5(\rho-0.1+3\delta)&<\gamma+2e_1 ,
  \end{split}
\end{equation}
with gaps at least $\delta/10$ in the strict inequalities.
The divisors $G_*,E_1$ may be one.

\subsect{II. One prime in the variable factor}
Let $u$ be the whole part composed of small and intermediate
primes, of size $m$. Let $t$ be the least large prime divisor,
of size $r$, and write $\ell=utp$.
Require $r>b(m)=0.1+m/5$. Define
\begin{align*}
 F(m)&=\min\left(\frac{0.5+3m}6,\frac{1+3m}{10}\right),&
 F_*(m)&=\frac{0.7+m}{6}-16\delta,\\
 l(m,r)&=0.25-1.5m-r+12\delta,&
 D_r&=(0.5-3r)/5-4\delta .
\end{align*}
Use either of the following rules.
\begin{enumerate}
\item[(a)] $p$ is prime,
$0.056\le m\le0.1-\ve$ and $r\le F(m)-e/2$.
\item[(b)] $p$ is a prime or a product of two primes,
$0.0715\le m\le0.1-\ve$, $r\le F_*(m)$ and some divisor
of $u$ has size $v$ with
\begin{equation}\label{eq:extra}
                         l(m,r)\le v\le D_r .
\end{equation}
The divisor one suffices if $l(m,r)\le0$.
\end{enumerate}

\subsect{III. Two primes in the variable factor}
There are exactly two intermediate primes of sizes $a<b$ and
one or two large primes. Let $s$ be the size of the whole small part.
Put $m=b+s$ and $r=a+b$ for this family only. Require
\begin{align}
  & b\ge0.0623,\qquad
      0.0715\le m\le0.1-\ve,\qquad
                  r\ge0.25-1.5m+\ve,\notag\\
  & a+\ve\le\min\left(b,\ 0.14-b,\ \frac{1.1-7b}{9},\
                                      \frac{0.8-7b}{3}\right).
                                                          \label{eq:third}
\end{align}
Require each large prime to have size at least
\begin{equation}\label{eq:threshold3}
            \pi_*(a,b)=\max(0.12,2a,9a+8b-1)+\ve .
\end{equation}
The small and intermediate part has size $r+s>0.1$ in III,
so II and III are disjoint. The examples of
Section~\ref{sec:question} use II(b) and III, respectively,
with the preliminary requirements understood.

\subsect{How we use the results on primes}
For I apply \cite[Theorem 1.3]{Div} with its second and third
grouping divisors equal to one. Its central condition on $V$
is satisfied with margin throughout our interval, by the
overlapping rows of \cite[(1.5)]{Div}.
For later use the same test in \cite[Proposition 2.1]{Div}
gives \eqref{eq:type} when the variable factor, a divisor
of its complement and a first grouping divisor have sizes
$\rho,\gamma,e_1$ with
\begin{equation}\label{eq:Div}
   \gamma+e_1+3\delta<\beta<\rho-3\delta,\qquad
    5(\rho-0.1+3\delta)<\gamma+2e_1,\qquad \rho<1/4 .
\end{equation}
Here and in what follows $x=NM=X^{1+o(1)}$, $N=x^{1/2-\beta}$,
and all strict inequalities in applications have fixed margins.
In particular $\beta$ is a length parameter from this point on.

We recall two reductions that specify exactly which estimates
for convolutions we require.
\begin{enumerate}
\item For II(a) it suffices to have \eqref{eq:type} for
$0\le\beta\le0.1$, with the prescribed moduli, and the
three-smooth-factor estimate of \cite[Proposition 5.4]{May}
with remaining exponent at most $0.1+o(1)$. This is
\cite[\S11]{Div} from the product separation onwards.
In that argument Heath-Brown's identity \cite{HB} leaves a
subproduct with exponent in $[0.4,0.6]$ up to $o(1)$,
a long free factor handled by counting, or three smooth factors
with the stated remainder. The shorter group in the first
case satisfies \eqref{eq:sw}. The same argument applies if
different witnesses for the bilinear bounds are used in each
box.
\item For II(b) and III put
\[
       \theta=0.5-m+4\delta,\quad h=1-3\theta/2,\quad
                    b_\theta=(3\theta-1)/2.
\]
We have $2/5<\theta<3/7$. Take $W$ of size $m$, namely $u$
in II(b) and the larger intermediate prime times the small
part in III. Suppose also that some divisor has size $\rho$ in
\begin{equation}\label{eq:triple}
                b_\theta+4\delta<\rho<3m-17\delta .
\end{equation}
These are the hypotheses on $V,W,R_*$ of \cite[Theorem 2.1]{Fifth}.
That result gives the estimate with arbitrary logarithmic
saving for the weight
\[
                     \ind_{\PP}-24\ind_{\cR}
\]
on $(X\LL^{-C},X]$ for every fixed $C>0$, with both maxima.
Here $\cR$ consists of products of five distinct primes
$>X^{1-2\theta}$, every pair of product $<X^\theta$.
In particular this use of the weight requires no estimate
for such products in advance. Adding back $24\ind_{\cR}$
will recover the prime count itself, with both maxima.
\end{enumerate}
In the second reduction $\theta$ must be fixed on the family.
Partition the $m$ interval into finitely many subintervals of
length at most $\delta/100$, taking the displayed formula at the
right endpoint of each. The bounds on $W$ then have the required
margin, and we will have slack exceeding $\delta/2$ in
\eqref{eq:triple}. We can use the upper bound
$0.25-1.5m+6\delta$ for $b_\theta$ with the actual $m$.

\begin{lem}\label{lem:five}
In the second reduction it suffices to have \eqref{eq:type}
throughout the additional range
\begin{equation}\label{eq:five}
                 0.1\le\beta\le0.25-1.5m+6\delta ,
\end{equation}
with small fixed extensions allowed by the margins.
\end{lem}
\begin{proof}
For a product in $\cR$ of size $1-o(1)$, order the five
prime sizes $z_1\le\cdots\le z_5$. Then
\[
        2(z_3+z_4+z_5)<3\theta,\qquad
                        h-o(1)<z_1+z_2\le2/5.
\]
The lower bound follows by adding the three pair inequalities.
The upper bound follows by averaging all ten pairs. Use the
subdivision in \cite[\S\S5--6]{Fifth}. Products at the boundaries
and repetitions are negligible as there, and every comparison
is settled on a box. More explicitly, on each interval of
a grid of mesh $X\LL^{-B_1}$ use boxes of relative width
$\LL^{-B_2}$. Products at a grid endpoint or pair threshold
occupy a band of that relative width in the product or pair,
respectively. At an endpoint count integers in the class. For
a pair threshold sum $O(X/(d\ell)+1)$ over all integers
$d$ in the band about $X^\theta$ that could divide a term
in the class. They have harmonic sum $O(\LL^{-B_2})$ and
there are $O(X^{3/7})$ of them. A repeated prime $p$ satisfies
$X^{1-2\theta}<p\le X^{2/7}$, so a sum over $d=p^2$ saves
a power. Each product has at most $5!$ representations in
all the boxes together. The same estimates hold on averaging
over classes. Choose $B_1$ for the final saving, then $B_2$
sufficiently large for the sum over the grid. For a nonempty box choose the indices
of the smallest pair of one point of the box and keep them
throughout. The sum of their sizes changes by $o(1)$.
This avoids introducing an ordering condition between the
two groups. One can count ordered tuples and divide by $5!$.
The two-prime coefficients satisfy \eqref{eq:sw} by fixing
one prime and applying Siegel--Walfisz to the other, whose
size is bounded below. Thus the product of those two against
the product of the other three is covered by \eqref{eq:five}.
Summing over the logarithmically many boxes costs only powers
of $\LL$.
\end{proof}

All applications on the moduli take one factorization per
modulus and split the witnesses and complements into dyadic
ranges. The convolution scales have product between
$X\LL^{-C'}$ and $O(X)$ for some fixed $C'$. Thus the level
in base $x$ is $1/2+\delta+o(1)$ and the lower size
condition in \eqref{eq:size} holds for sufficiently large
$C_*$. The initial segment up to $X\LL^{-C}$ costs
$O(X\LL^{1-C}+Y\LL)$ with the logarithmic weight by direct
counting. Varying the savings before summing the boxes gives
any desired final saving. To pass between the two prime weights
use partial summation. The squares of primes in a reduced class
cost $X^{o(1)}(1+\sqrt X/q)$ for modulus $q$ by the root count
at prime powers, and higher powers cost $O(X^{1/3}\LL^2)$
per modulus. Thus both weights in Theorem~\ref{th:main}
are covered.

\section{Checking the lengths}\label{sec:size}

In the bilinear estimates write $d=\log_x(QR)-1/2$.
In all calculations we can take $0\le d\le\delta$ up to $o(1)$.
A fixed margin allows us to neglect these errors. All sizes of
parameters in this section are exponents, so products correspond
to sums. The condition $Q\ge x^{1/4}$ and the gap $R\gap Q$
will hold throughout.

\subsect{II(a)}
The prime $t$ satisfies the condition for three smooth factors,
since $0.1<r-4\delta$ and $0.1<(0.5+\delta-r)/2-2\delta$.
For a sufficiently small fixed $\epsilon>0$, the divisor $V$
handles $0\le\beta\le3\delta+\epsilon$ by the central part of
\cite[\S11]{Div}. Use \eqref{eq:Div} with variable factor $u$
and trivial grouping divisors for
$3\delta+\epsilon\le\beta\le m-3.5\delta$.

For $m-3.5\delta\le\beta\le0.1$ take $t$ as the label,
$g=u/w_*$, $s=w_*$ in Proposition~\ref{prop:single}.
The preliminary requirements ensure coprimality. Put
\[
  p_0=0.5+d-m-r,\quad k=r-\beta-d,\quad u_0=\beta+d,\quad
          e_0=(5r-0.5-m)/2+w+7.5d .
\]
These are the sizes of $P,K,U,E$, respectively. We have $e_0\ge0$
since $r>b(m)$. We have
\[
       2d<k,\qquad 2(k+2d)<r,\qquad m-w+4d<u_0 .
\]
Indeed $r>0.1+m/5$, $r-2m+9\delta\le(0.5-9m)/6+9\delta<0$
and $w\ge7\delta$. These verify the initial size conditions
including \eqref{eq:cost}. The remaining tests follow from
\begin{align*}
 e_0+r/2-u_0 &\le (6r-0.5-3m)/2+w+10\delta,\\
 4e_0+m-w-2u_0 &\le 10r-1-3m+3w+35\delta,\\
 4e_0+m-w+p_0/2-4u_0 &\le (19r-1.5-11m)/2+3w+40.5\delta .
\end{align*}
All three are strictly negative with margin by
$r\le F(m)-(w+25\delta)/2$. For the third, already
$19r-1.5-11m\le(0.5-9m)/6$ before the withdrawal.
Here we used the bound one
for the minimum in \eqref{eq:oneprime}.

\subsect{II(b)}
Use $t$ as the witness in \eqref{eq:triple} when $l(m,r)\le0$
and $tu$ otherwise. In the first case $r\ge0.25-1.5m+12\delta$.
In the second, $r+m$ exceeds the lower threshold by $r>b(m)$
and $m\ge0.0715$. Both upper bounds follow from $r<2m-17\delta$.
Hence we may use Lemma~\ref{lem:five}.

For $\beta$ in \eqref{eq:five} with $\beta\le r-4\delta$,
use Proposition~\ref{prop:single} with $g=u,s=1$.
Use $p_0,k,u_0$ as above and
\[
                  e_0=(5r-0.5-m)/2+7.5d .
\]
The three initial comparisons now follow from
$r-\beta\ge4\delta$, $r\le2/15$, $\beta\ge0.1$
and $m\le0.1-\ve$.
If there are two primes in $p$, both have size at least $r$,
so the larger has size at most $p_0-r$ up to $o(1)$.
Here $3r<4u_0$ and $(p_0-r)/2<2u_0-m$ with fixed margins,
using $r\ge0.1+m/5$ for the second.

For the other comparisons it suffices to check negativity of
\begin{equation}\label{eq:fivegaps}
 \begin{split}
   &e_0+r/2-u_0,\quad 4e_0+2m+p_0-6u_0,\quad
                4e_0+m+p_0/2-4u_0,\\
   &2e_0+p_0/2+2m-4u_0,\qquad
                   6e_0+2m+p_0-r/2-6u_0 .
 \end{split}
\end{equation}
The second uses $GP/U^4$ to bound the minimum.
The last two are needed only with two primes.
All five increase with $r$ and decrease with $\beta$.
At $\beta=0.1$, $d=0$ and $r=(0.7+m)/6$ their values are
\[
                 0,\quad -z/2,\quad -(0.5-m)/12,\quad
                       -5z/4,\quad -z/4,\qquad z=0.1-m.
\]
The coefficients of $r$ in \eqref{eq:fivegaps} are
$3,9,19/2,9/2,27/2$, and those of $d$ are at most $40$.
Thus the withdrawal of $16\delta$ in $F_*(m)$ suffices.
This proves the claim up to the join.

Next apply Proposition~\ref{prop:join} to the two primes $t,w_*$
throughout \eqref{eq:join}. If we still have lengths to cover
then $l(m,r)>0$. For $\beta\ge r+3.5\delta$ adjoin the divisor
of size $v$ in \eqref{eq:extra} to $t$, and use $t$ as the
grouping divisor $E_1$. With $\rho=r+v,e_1=r,\gamma=0$,
\eqref{eq:Div} reduces to
\[
        r+3\delta<\beta<r+v-3\delta,\qquad
                         3r+5v+15\delta<0.5 .
\]
The upper bound for $\beta$ in \eqref{eq:five} and the two
ends of \eqref{eq:extra} give both comparisons with margins.
The joins allow the stated $o(1)$ perturbations by decreasing
the margins.

\subsect{III}
For \eqref{eq:triple} use the product of the two intermediate
primes, of size $r$. For \eqref{eq:five} use
Proposition~\ref{prop:pair} with this product, the prime of
size $b$ as the grouping divisor and the small part as the
factor of size $s$. Thus the sizes of $K,T,U,Q$ are
\[
            r-\beta-d,\quad \beta+d-b,\quad\beta+d,
                         \quad 0.5+d-r .
\]
The lower bound for $r$ and $b+s\le0.1-\ve$ give
$Z\gap K$, $Z^2K\gap A$ and $S\gap T$.
Also $2a<\pi_*(a,b)$ and $r+8d<(0.5+d-r)/2$ with fixed gaps.
The remaining tests are most stringent at $\beta=0.1$.
At $d=0$ the fourth moment and the terms in
\eqref{eq:mix2} not involving $P_-$ require
\[
        3a+7b<0.8,\qquad 9r<1.1+2b,\qquad 5r<0.7 ,
\]
respectively. In the latter two comparisons it suffices to
subtract $25\delta$ and $13\delta$ from the right sides to
allow for $d$. The first only improves. For the term with $P_-$
use the infimum of \eqref{eq:threshold3} on a dyadic box to
specify $\log_x P_-$ up to $o(1)$. The changes in $a,b$ on
such a box are $o(1)$ and we have
\[
             9r-1-b-5(\beta-0.1)+26d<\pi_*(a,b).
\]
Thus \eqref{eq:third} and \eqref{eq:threshold3} suffice. This proves
\eqref{eq:bv} on the whole family.

\section{Counting the moduli}\label{sec:count}

It remains to prove \eqref{eq:density}. We give the count in
some detail since the same modulus can have many witnesses in
Section~\ref{sec:family}.

Fix $0<c<1$ and work on $(cY,Y]$. A cost will mean an upper
bound for the limiting upper proportion in this interval.
A gain is a lower bound for the limiting lower proportion.
We omit $o(1)$ in the costs and gains.
Let $s$ be the size of the whole small part, and $m_0$ that
of the whole small and intermediate part. These sizes count
multiplicities. We shall bound failures of I with $m_0<0.1$
and with $m_0\ge0.1$ separately. From the first bound we
will subtract two gains from II. The second bound will allow
one subtraction from III.

\subsect{Measures on the sizes}
After specifying factors of product $n$, suppose the remaining
cofactor has no prime divisor of size at most $v$.
Put $u=\log_X(Y/n)/v$. The proportion with this specification
is
\begin{equation}\label{eq:buch}
                    \frac{\omega(u)+o(1)}{nv\LL},
\end{equation}
uniformly for $v$ in a compact subinterval of $(0,\infty)$ and
$u$ in a compact subinterval of $(1,\infty)$, by the theorem
of Buchstab \cite{Buch} applied at both ends of the interval.
For uniformity, first take the prime threshold to be $T^{1/u}$
at an endpoint $T$. After normalization by $(\log T)/T$,
the counting functions are monotone in $u$ with continuous
limit $u\omega(u)$, so convergence is uniform on compact
intervals. Changing from the upper to the lower endpoint
changes the relevant $u$ by $O(1/\LL)$.
The normalization here is
\[
 t\omega(t)=1\quad(1\le t\le2),\qquad
             (t\omega(t))'=\omega(t-1)\quad(t>2).
\]
We can always use $1$ in place of $\omega(u)$ for an upper
bound down to $u=1$ and below if the cofactor size is bounded
away from zero. Up to $u=2$ the cofactor can only be prime
and we use the prime number theorem or the empty set.

For primes, the reciprocal weights give the measure $\dd t/t$
on sizes bounded away from zero. For unrestricted integers the
corresponding measure is $\LL\dd t$. These assertions follow
by Mertens' theorem and harmonic summation. Thus, for example,
if $n$ has one unrestricted factor of size $s$ and distinct
specified primes of sizes $b_i$, the measure from \eqref{eq:buch}
is
\[
             \omega(u)\frac{\dd s}v\prod_i\frac{\dd b_i}{b_i}.
\]
It is an upper bound when a modulus may be counted more than
once. The passages to integrals can be made first on fixed
boxes, then by refinement. Boundaries of measure zero may be
approached from the appropriate side. We use \eqref{eq:buch}
also for the harmonic measure on an interval of sizes of a
rough integer, by partial summation. On such intervals the
measure divided by $\LL$ has density
$\omega(t/v)/(v\LL)$ with respect to $\dd t$, with
$o(1/\LL)$ error in integrals on compact subintervals of $t>v$.

We use the bounds
\begin{equation}\label{eq:omega}
           \omega(t)\le0.568\quad(t\ge1.8),\qquad
           \omega(t)\le0.6\quad(t\ge5/3).
\end{equation}
Section~\ref{sec:integer} gives an integer verification.

\subsect{Small factors}
The sum of $1/n$ over all integers with prime factors of size
at most a fixed $v>0$ is at most $(1.8+o(1))v\LL$, by Mertens'
product theorem. Weighting also by $\log_X n$ multiplies the
sum by
\[
                     \sum_{p\le X^v}\frac{\log_X p}{p-1}=v+o(1).
\]
For $v<0.1$ the mean size of the entire part of the modulus on
these primes is also $v+o(1)$. Indeed one sums the proportions
of multiples of $p^i$ over $p\le X^v$ and $p^i\le Y$, weighted
by $\log_X p$. The count of powers handles the rounding errors.
We can discard all multiples of squares of primes of size at
least $L$ at cost zero, by summing $1/p^2$ and the rounding
errors for $p\le\sqrt Y$.

Finally we record a consequence of I. Suppose a product
of small and intermediate factors of size $z\le0.1-4\delta$
contains $w_*$. Then a large prime of size
\begin{equation}\label{eq:next}
                    0.1+5\delta<r\le0.1+(z-e)/5
\end{equation}
suffices. Use the product as $W$, $G_*=W/w_*$, the large
prime as $R_*$ and $E_1=1$ in \eqref{eq:firsttest}.

\section{The first product past the threshold}\label{sec:first}

Here are the exclusions used in both parts of the count.
They will be charged once, even when we subtract gains.
Put
\[
           c_0=1.8\cdot0.568,\qquad v=102\delta,\qquad
                                  z_0=\log(0.1/B).
\]

\subsect{Two small prime divisors}
Let $t_0$ be the size of the part supported on primes of size
below $L$. Discard $t_0>0.01$ and then the absence of a
prime of size in $[L,\eta]$. This costs at most
$100L+c_0L/\eta$. Use the mean size for the first cost. For
the second, fix the part of size $t_0$, use \eqref{eq:omega}
for the cofactor with threshold $\eta$, and sum the harmonic
weights of the first part. In the same way, using $0.1$ in
place of $0.01$, we enforce the requirement on $V$ for
$10v+c_0v/0.037$. We also discard a large prime of size
at most $0.1+5\delta$ at cost at most $50\delta$ by Mertens'
theorem.

\subsect{The initial product}
Let $d$ be the size of a product of zero, one or two
intermediate primes. For every such choice exclude
\[
               0.1-4\delta-t_0-w\le d\le0.1+5\delta.
\]
Throughout the band $d>0.0889$. For one or two intermediate
primes the density of harmonic mass per unit size is at most
\[
                       1/0.0889+z_0/(2B)<24 ,
\]
where the factor $1/2$ comes from unordered pairs. Fix the
part of size $t_0$, the prime of size $w$ and the intermediate
primes chosen. The remaining cofactor has size $>0.38$ and
no prime of size at most $w$. Thus the cost is at most
\begin{equation}\label{eq:firstcost}
 24 c_0 L\int_L^\eta (L+w+9\delta)\frac{\dd w}{w^2}
       \le 24c_0 L\big(\log(\eta/L)+1+9\delta/L\big).
\end{equation}
The first $L$ in the integrand results from the harmonic sum
weighted by $t_0$.

\subsect{Adding small primes}
Starting from each such product of intermediate primes, adjoin
all small prime factors in increasing order with multiplicity.
From the inclusion of $w_*$ onwards, exclude any product of
size in the band
\[
                         [0.1-4\delta,0.1+5\delta].
\]
Write $v'$ for the size of the next small prime, fixing that
prime as well, or take $v'=B$ if this is the last product.
The remaining cofactor has size $>0.35$ and no prime of size
at most $v'$. The small part of the observed product has all
prime factors of size at most $v'$.

To bound the harmonic sum of observed products in the band,
multiply each weight by the size of the product divided by
$0.1-4\delta$. Expand the numerator by marking a prime power
$p^j$ dividing the product with weight $\log_X p$.
For $j\ge2$ the harmonic weight of the marked powers with
this factor is $O(1/\LL)$. For $j=1$ the sum of $(\log_X p)/p$
in any translate of the band is at most $9\delta+o(1)$.
In either case the remaining factors have harmonic sum at most
\[
                  (1+z_0+z_0^2/2)(1.8+o(1))v'\LL ,
\]
whether the marked prime was small or intermediate. The factor
$v'\LL$ cancels against the denominator in \eqref{eq:buch}.
The last product contributes once and the choices for the
next prime give an integral of $\dd v'/v'$. The total cost
of this exclusion is at most
\begin{equation}\label{eq:crosscost}
       c_0(1+z_0+z_0^2/2)(1+\log(B/L))
                              \frac{9\delta}{0.1-4\delta}.
\end{equation}

\subsect{Consequence for a failure}
For $d\le0.1+5\delta$ the size just after including $w_*$
is below $0.1-4\delta$. Suppose a first crossing occurs, from
$z'<0.1-4\delta$ to $z'+a>0.1+5\delta$, with $a\le B$.
Take $W$ equal to the product before the crossing, $E_1=W/w_*$,
$G_*=1$ and $R_*$ the product after it. We have $z'+a<0.14$
and
\[
             3z'+5a+2w\le0.3+5B+2\eta=0.4995.
\]
These give all the margins in \eqref{eq:firsttest}. Thus if
I fails outside the exclusions, for every choice of $d$ as above
we have
\begin{equation}\label{eq:below}
             d\le0.1+5\delta\quad\Longrightarrow\quad
                                  d+s<0.1-4\delta .
\end{equation}

\section{When the small and intermediate part has size below one tenth}
\label{sec:volumes}

Put $m=m_0<0.1$. There are at most two intermediate primes.
Thus \eqref{eq:below} gives $m<0.1-4\delta$ for a failure.
A large prime must occur. We may assume that the first such
prime has size $r>b(m)$, by \eqref{eq:next}, after paying for a
band of width $e/5$. We also pay for a band of width $e/2$ at
the upper end of II(a), to use the whole range up to $F(m)$
in the subtraction.

\subsect{Cost of the bands}
Fix the part $u$ of size $m$. In either band we have $r\ge0.1$,
and the cofactor after removing $u$ and the prime of size $r$
has size $>0.26$ and no prime factor of size at most $0.1$.
By \eqref{eq:buch} and \eqref{eq:omega} the cost is at most
\begin{equation}\label{eq:bands}
   \frac{7}{10}\cdot56.8\limsup_{X\to\infty}
       \frac1\LL\sum_u\frac{w+25\delta}{u}
     \le\frac{7}{10}\cdot56.8\big(0.18L\log(\eta/L)+2.5\delta\big).
\end{equation}
For the first summand fix $w_*$, the first prime of size at
least $L$. The remaining primes in $u$ have sizes below $L$
or in $[w,0.1]$. Thus the remaining harmonic sum is at most
$(1.8+o(1))L\LL(0.1/w)$ by Mertens' product theorem.
Multiply by $w$ and sum $1/w_*$ over $w\in[L,\eta]$.
For the constant summand use the harmonic sum up to $X^{0.1}$.

\subsect{The initial bound}
We now count all moduli for which $m<0.1$ and the remaining
cofactor has no prime divisor of size at most $b(m)$. For
each such $m$ the factor $u$ can be an arbitrary integer of
that size. By \eqref{eq:buch}, the resulting proportion has
limit
\begin{equation}\label{eq:maincost}
    \int_0^{0.1}\omega\left(\frac{0.5+\delta-m}{b(m)}\right)
                    \frac{\dd m}{b(m)}
     \le 5\int_{10/3}^5\frac{\omega(t)}{5+t}\dd t+5\delta .
\end{equation}
Use the argument of $\omega$ as the new variable of integration.
The upper endpoint is $5+10\delta$.

\subsect{How often is the extra divisor present?}
For II(b) we need a lower bound for the harmonic proportion
of $u$ having a divisor of size in $[l(m,r),D_r]$. We will use
rectangles in $m,r$ inside the range of II(b), ignoring for
this purpose the condition on the divisor. On a given rectangle
take $l$ an upper bound for $l(m,r)$ and $H$ a positive lower bound
for $D_r$. Use the following fraction of the full harmonic mass,
where $v'=2(H-l)/(H+l)$ in the third case only,
\begin{equation}\label{eq:chance}
  \sigma(l,H)=
   \begin{cases}
     1& l\le0,\\
     1-0.6l/H & 0<2l\le H,\\
     v'-(v')^2/2 & H/2<l<H,\\
     0 & l\ge H .
   \end{cases}
\end{equation}
Indeed, in the first case use the divisor one. In the second,
a prime of size in $[l,H]$ suffices. If there is none, multiply
the primes of size below $l$ until the product first reaches
size $l$. The size will then be $<2l\le H$. Failure thus
requires the part on all primes of size at most $H$ to have
size below $l$. By \eqref{eq:buch} in harmonic measure, the
lost fraction is at most
\[
             \int_0^l\omega((m-y)/H)\frac{\dd y}{H}
                           \le 0.6l/H
\]
at size $m$. Here $H\le0.03142$, $m\ge0.0715$ and
$(m-l)/H>5/3$. In the third case use just the first two
terms of inclusion-exclusion for divisibility by a prime of
size in $[l,H]$. Since $2H<m$, Mertens' theorem gives at least
$z-z^2/2$ of the mass where $z=\log(H/l)<1$.
Now $v'\le z$. These arguments apply also on every fixed
subinterval of the rectangle in the $m$ variable. They
bound the mass for the single common requirement $[l,H]$.

\subsect{Two subtractions}
In the domain of \eqref{eq:maincost} write $p_0=0.5+\delta-m-r$.
Restrict to one or two further primes after the prime of size
$r$, ordered by size. The measures of these two disjoint cases
are, respectively,
\begin{equation}\label{eq:gains}
       \frac{\dd m\dd r}{r p_0},\qquad
             \log(p_0/r-1)\frac{\dd m\dd r}{r p_0}
                                       \quad(p_0>2r).
\end{equation}
For the last prime use the prime number theorem. With two
primes, integrate the size $v'$ of the next to last one,
using $\int_r^{p_0/2}\dd v'/(v'(p_0-v'))=\log(p_0/r-1)/p_0$.

For the first measure take full weight for II(a), using $F(m)$
as agreed above. On the remaining part use the weight
\eqref{eq:chance} on rectangles in II(b). For the second
measure use only the latter rule on II(b). Denote the two
gains by $I_1,I_2$. In particular no rectangle in the first
count gets both weights. We may count these gains before the
preliminary exclusions since we have separately paid for all
the excluded moduli.

\section{The largest intermediate primes}\label{sec:last}

Now $m_0\ge0.1$. Work outside the exclusions and suppose I
fails. Set $\lambda=0.5+s-D$. If a group of intermediate
primes of size $d$ satisfies $d+s<0.1-4\delta$ and another
intermediate prime of size $a$ gives $d+a>0.1+5\delta$, then
\begin{equation}\label{eq:twostep}
                              3d+5a\ge\lambda .
\end{equation}
Otherwise take $E_1$ equal to the group, $W$ equal to $E_1$
times the small part, $G_*$ equal to the small part divided
by $w_*$, and $R_*$ equal to $E_1$ times the prime of size $a$.
The two margins in \eqref{eq:firsttest} involving the grouping
divisors are at least $w-6\delta$ and $D-w-15\delta$.
Also $5(d+a)<0.5+s+2d-D<0.7$.
Together with \eqref{eq:below} this restricts the possible
partners of each intermediate prime. There are at least two
by \eqref{eq:below}.

\subsect{Largest size below $0.0623$}
Every pair has sum below $0.1-s-4\delta$ by \eqref{eq:below}
and \eqref{eq:twostep}, since $8\cdot0.0623<0.5-D$. Thus there
are at least three. Write $a<b<c'$ for the sizes of the three
largest. Then
\[
 \begin{aligned}
  &B<a<b<c'<0.1-b,\qquad a\ge h'=\max(B,(0.5-D-3(b+c'))/5),\\
  &s\le\min(0.1-b-c',8b+3c'-0.5+D).
 \end{aligned}
\]
Indeed $a+b+c'>0.1+5\delta$ and we may use
\eqref{eq:twostep} with $d=b+c'$. Fix the small part and these
three primes. The cofactor has size $>0.34$ and no prime of
size at most $B$. Hence the cost is at most
\begin{equation}\label{eq:triplecost}
 T=\frac{0.568}B\int_B^{0.05}\frac{\dd b}b\int_b^{0.1-b}\frac{\dd c'}{c'}
     \log_+(b/h')\min(0.1-b-c',8b+3c'-0.5+D)_+.
\end{equation}
Here $t_+=\max(t,0)$ and $\log_+ t=0$ for $t\le1$,
$\log_+ t=\log t$ otherwise.

\subsect{Largest size $b\ge0.0623$}
Let $j$ count the other intermediate primes. Each has size at
least $h=\max(B,(\lambda-3b)/5)$ by \eqref{eq:twostep}, since
$B+0.0623>0.1+5\delta$. As $h\le b$, we have
\[
         s\le t(b)=\min(0.1-b,8b-0.5+D).
\]
Any large prime has size at least $k=0.1+(b+s-D)/5$ by
\eqref{eq:next} with $z=b+s$ and $D\ge e$.

For $1\le j\le3$ fix all the intermediate primes and the
small part. The cofactor has size at least $0.4-jb+\delta+o(1)$.
In \eqref{eq:buch} with threshold $k\le0.12$, we can use
$0.568,0.601,1$ respectively to bound $\omega$, by
\eqref{eq:omega} and the formula up to $2$.
For $j\ge4$ fix just four of the other intermediate primes
along with the largest and the small part. The remaining
cofactor has size at least $\delta+o(1)$ and no prime of size
below $h$. Use the bound one with threshold $h$. The possible
overcount is harmless.

In all four cases let $a$ be the smallest size among the
$\min(j,4)$ other intermediate primes chosen. Each of the
others in this group has size $u\in[a,b]$ and, by
\eqref{eq:below} or \eqref{eq:twostep} with $d=u$,
\[
                     u\le0.1-s-a\quad\text{or}\quad
                     u\ge(\lambda-5a)/3.
\]
Thus the harmonic mass of its choices is bounded by
\[
 W(a)=\min\left(\log(b/a),\log_+\frac{0.1-s-a}a
           +\log_+\frac b{\max(a,(\lambda-5a)/3)}\right).
\]
Dividing by the factorial of the number still to be chosen
after $a$, we obtain a cost at most
\begin{equation}\label{eq:paircost}
 J=\int_{0.0623}^{0.1}\frac{\dd b}b\int_0^{t(b)_+}\dd s
       \int_h^b\frac{\dd a}a
       \left(\frac{0.568+0.601W(a)+W(a)^2/2}{k}
                                +\frac{W(a)^3}{6h}\right),
\end{equation}
where the inner integral is zero if $h>b$.

\subsect{The third subtraction}
Consider the set counted for $j=1$, imposing just the size
ranges in \eqref{eq:paircost} and the roughness condition with
threshold $k$ on the cofactor. Take $m=b+s$, $r=a+b$ and impose
\eqref{eq:third} within these ranges. Then $s\le0.1-b<B$,
so the factor of size $s$ may be any integer of that size.
Write $p_0=0.5+\delta-b-s-a$ for the remaining size.
It exceeds $0.3$. A single prime here satisfies
\eqref{eq:threshold3} since $r<0.14$ and $\pi_*(a,b)<0.27$.
We also allow two ordered primes, each of size at least
$\pi_*(a,b)$. This threshold exceeds $k$, so both sets are
included in the one counted for $j=1$. They give III apart
from preliminary exclusions. As in \eqref{eq:gains}, their
combined proportion has limit
\begin{equation}\label{eq:gainthree}
          I_3=\int\left(1+\log_+\left(\frac{p_0}{\pi_*(a,b)}-1\right)\right)
                       \frac{\dd b\dd s\dd a}{ba p_0}
\end{equation}
on the indicated domain. Thus we may use $J-I_3$ for the
second cost in this section.

\section{Rational bounds for the proportion}\label{sec:integer}

We give details to reproduce the numerical step. All decimal
constants in the computation denote rationals. The accompanying
program \texttt{proportion\_checks.py} uses integer arithmetic,
with exponents in units of $10^{-8}$ and logarithms and
proportions in units of $10^{-16}$. The first few costs use
fractions before the final rounding.

\subsect{Buchstab's function and logarithms}
Let $n=180000$ and set $f_i=1$ for $n\le i\le2n$.
For $2n\le i<5n$ use
\[
                 f_{i+1}=f_i+\left\lceil
                             \frac{f_{i+1-n}}{i-n}\right\rceil_* ,
\]
where the ceiling rounds upwards to units of $10^{-16}$.
Then $f_i\ge(i/n)\omega(i/n)$ by induction. Indeed $t\omega(t)$
is nondecreasing. To bound $\omega(t-1)$ on a cell use the
numerator at the right and denominator at the left. The same
rule verifies $nf_{i+1}/i\le0.568$ for $1.8n\le i<5n$.
This bound propagates on successive intervals of length one
by the differential equation, giving \eqref{eq:omega} with
the initial formula. For the integral in \eqref{eq:maincost}
including its factor five, sum
$5nf_{i+1}/(i(i+5n))$ rounded up, from $i=10n/3$ to $5n-1$.

For $x\ge y>0$ put $v=(x-y)/(x+y)$. The series in odd powers
gives
\[
                   2v\le\log(x/y)\le 2v+\frac{2v^3}{3(1-v^2)}.
\]
For the exclusions extract powers of two to reduce the
ratios to $[1,2]$ before applying the upper bound.

\subsect{Meshes}
For $T$ use $10^{-5}$ on both axes. For $J$ use
$0.000025$, $0.000125$, $0.000225$ on $b,s,a$, respectively.
Replace upper endpoints by upper bounds and lower endpoints
by lower bounds, then use the unfavourable end of each cell
separately in each factor. For instance on
$[b,b']\times[s,s']\times[a,a']$ in $J$ an upper bound for
the last logarithm in $W$ uses numerator $b'$ and denominator
$\max(a,(0.5+s-D-5a')/3)$ rounded down. Integrate the constant
term in the parentheses of \eqref{eq:paircost} in $a$
using the logarithm.

For $I_1,I_2$ use steps of at most $10^{-5}$ on $m,r$.
The lower $r$ endpoint uses $b(m)$ at the right of a cell
in $m$, the upper endpoints use $F,F_*$ at the left.
A cell crossing the boundary of the full-weight range gets
at most the second weight from \eqref{eq:chance}.
Use the lower endpoints in $m,r$ for an upper bound on
$l(m,r)$ and the upper endpoint in $r$ for a lower bound on
$D_r$, rounding outwards for the quantities and hence inwards
for the divisor interval. The denominator $rp_0$ in
\eqref{eq:gains} is largest at the upper $r$ and lower $m$.
Bound $\log(p_0/r-1)$ from below using the upper $m,r$ and
dropping $\delta$ in this logarithm.
For $I_3$ take steps of at most $0.000025$ on $b,s$.
Integrate $\dd a/a$ over an interval common to the entire
cell, using the largest possible lower bound and the smallest
possible upper bound. For the contribution of the logarithm in \eqref{eq:gainthree},
divide that interval into eight parts, with cuts rounded down
to the exponent grid. Use the upper $a,b,s$ of each box to
bound its logarithm from below. Throughout, bound $b$ and
$0.5+\delta-b-s-a$ separately from above in the denominator.

\subsect{Result}
The following are upper bounds for the costs and lower bounds
for the gains, in units of $10^{-16}$. The exclusions include
\eqref{eq:bands}.
\[
\begin{array}{lr@{\qquad}lr}
\text{Cost}&\text{Upper bound}&\text{Gain}&\text{Lower bound}\\
\hline
\eqref{eq:maincost}&5116952543925389&I_1&112339739104049\\
\text{Exclusions}&1746574835004&I_2&24511974057720\\
T&519211317072&I_3&21227770171539\\
J&131553509507437&&
\end{array}
\]
Subtract the costs from one and add the gains. The lower limit
in \eqref{eq:density} is at least $0.4907307643748406$.
For $c=0$ use the same estimate on $(cY,Y]$ for every fixed
$c>0$ and let $c$ decrease to zero. This completes the proof
of Theorem~\ref{th:main}.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The file \texttt{Proportion.lean} checks selected rational
inequalities, including the choice of the smallest pair, the
changes of factorization and the addition of the seven bounds.
The integral enclosures are computed in
\texttt{proportion\_checks.py}. The estimates for exponential
sums and the asymptotic arguments are not formalized.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}